\documentclass[12pt,a4paper,oneside]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,textwidth=135mm,textheight=202mm,centering,headheight=18pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsfonts,amsthm,mathtools,booktabs,array}
\usepackage{microtype,fancyhdr,xcolor,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[unicode]{hyperref}
\definecolor{ink}{RGB}{24,44,65}
\definecolor{sea}{RGB}{5,94,89}
\definecolor{clay}{RGB}{156,62,37}
\hypersetup{pdftitle={Catalyst cancellation for degenerations to products of shared labels},pdfauthor={David Ganz},pdfsubject={Multipartite tensor conversion},pdfcreator={LaTeX},colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\C}{\mathbb C}

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\id}{\mathbf 1}
\newcommand{\GL}{\mathrm{GL}}

\newcommand{\SU}{\mathrm{SU}}
\newcommand{\LU}{\mathrm{LU}}
\newcommand{\iso}{\simeq_{\GL}}
\newcommand{\lu}{\simeq_{\LU}}
\newcommand{\degto}{\rightsquigarrow}
\newcommand{\rest}{\longrightarrow}
\newcommand{\bp}{\boxtimes}
\newcommand{\op}{\operatorname}
\newcommand{\End}{\op{End}}
\newcommand{\tr}{\op{tr}}
\newcommand{\im}{\op{im}}

\newcommand{\rad}{\op{rad}}
\newcommand{\alg}{\mathcal A}

\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\proj}[1]{\lvert #1\rangle\!\langle #1\rvert}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hexp}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\Large\bfseries\color{ink}Catalyst cancellation for degenerations\\[3pt]to products of shared labels\par}
\vspace{8pt}
{\large David Ganz\par}
\end{center}
\begin{abstract}
Let $G$ be a product of diagonal tensors shared by subsets of a finite set of parties, with the registers at each party grouped together. For any complex tensor $X$ of the same local dimensions and any nonzero finite tensor $C$, we prove that $X\boxtimes C$ degenerates to $G\boxtimes C$ if and only if $X$ degenerates to $G$. The local maps may mix the system with the auxiliary registers. The source can be arbitrary. The result also holds for exact restriction and for local unitary equivalence of unit vectors.

A product inequality for minimum moment norms handles unstable auxiliaries. Algebras of operators transferable between sites detect all maximally entangled pairs and allow their unitary extraction at a balanced point. Weighted homomorphism counts then recover the coordinate magnitudes. Strictly positive contractions of coloured cubes remove phases, including roots of unity.

The argument extends to positive amplitudes with uniform local marginals, to certain sparse supports, and to fixed mixed catalysts under stochastic separable operations. We give a criterion in terms of the integral kernel of a support incidence matrix and a quantitative estimate for phase errors on a prescribed support.
\end{abstract}

\noindent{\small\color{sea}\textbf{Keywords.} Tensor degeneration, catalytic conversion, GHZ networks, moment map, local unitary invariants, multipartite entanglement.}
\clearpage
\tableofcontents
\clearpage

\section[The cancellation question]{The cancellation question}\label{intro}

Suppose three laboratories want to share a maximally entangled state between each pair. The joint target is the matrix multiplication tensor. A state on the same three local spaces can approach this target after borrowing and returning another resource. The resource may itself be tripartite, and each laboratory may operate jointly on all the registers it holds. Can the conversion be made without borrowing anything?

For three parties a positive answer follows from a more general comparison of closed orbits \cite[Theorem~1.3]{Three}. In four parties there is a genuine obstruction. Even local unitary equivalence after adjoining a common state need not imply local unitary equivalence before adjoining it \cite[Theorem~1.2]{Three}. We ask instead which \emph{targets} allow cancellation for any number of parties. The motivating example suggests placing a maximally entangled pair on each edge of a graph. We will allow arbitrary hyperedges as well.

\subsection{The format}

Let $I$ be a finite nonempty set of labelled sites. All spaces are nonzero finite-dimensional complex Hilbert spaces. Unless otherwise indicated, tensors are nonzero. For two tensors on these sites write
\[
 X\in\bigotimes_{i\in I}V_i,\qquad C\in\bigotimes_{i\in I}U_i,\qquad
 X\bp C\in\bigotimes_{i\in I}(V_i\otimes U_i).
\]
The last tensor is $X\otimes C$ with factors regrouped by site. Regrouping never gives a permutation of sites. An invertible operation on $V_i\otimes U_i$ need not preserve either register.

For each $e\subseteq I$ of cardinality at least two choose $r_e\ge1$. With the standard orthonormal bases set
\begin{equation}\label{net}
 \Delta_e(r)=\frac{1}{\sqrt r}\sum_{a=1}^{r}
                      \bigotimes_{i\in e}\ket a_i,\qquad
 G=\mathop{\bp}_{e}\Delta_e(r_e).
\end{equation}
A factor has one-dimensional registers outside its edge. We call a two-site factor a \emph{wire}. A size-one factor may be omitted, and parallel factors can be combined by multiplying their sizes. At site $i$ the dimension is
\begin{equation}\label{natural}
                       d_i=\prod_{e\ni i} r_e .
\end{equation}
The convention for an empty collection is the unit scalar in dimension one at each site. Thus an isolated site does not increase the dimension budget. A \emph{shared label} is the common basis index in \eqref{net}. Even for binary labels, this construction differs from applying controlled phase gates to a collection of qubits as in the hypergraph states of \cite{Hyper}.

For tensors in identical formats, $X\degto Y$ means that $Y$ belongs to the closure of the orbit of $X$ under $\prod_i\GL(V_i)$. We use the ordinary complex topology. We write $X\rest Y$ for an exact product of linear maps sending $X$ to $Y$, and $X\lu Y$ for a product of unitaries doing so. A nonzero scalar in the first two relations and a phase in the third can be absorbed at a single site.

\begin{theorem}[Cancellation at a network]\label{main}
Take $G$ as in \eqref{net}. For every nonzero $X$ of format \eqref{natural} and every fixed nonzero $C$ of any finite format on $I$,
\begin{align}
 X\bp C\degto G\bp C &\quad\Longleftrightarrow\quad X\degto G,\label{deg}\\
 X\bp C\rest G\bp C &\quad\Longleftrightarrow\quad X\rest G,\label{exact}\\
 X\bp C\lu G\bp C &\quad\Longleftrightarrow\quad X\lu G.\label{lu}
\end{align}
The last equivalence is stated for unit $X$. In \eqref{exact} the conclusion gives invertible local maps.
\end{theorem}

The catalyst can have unused local dimensions and can lie in the null cone for its product of special linear groups. No structural hypothesis is imposed on $X$. For example $X$ need not have a diagonal presentation on any subset of the parties. The dimension assumption is significant. A product map from larger local spaces can discard information at the system sites as well as in the auxiliary registers.

\subsection{Which hypotheses can be varied?}

Here are three consequences, with the precise versions proved below.

\begin{enumerate}
\item Each of the three relations descends from a common positive power. This remains true if an arbitrary common factor is attached \emph{after} taking powers. For degeneration, the argument uses a direct sum of the intermediate products in the multiple-copy construction of Chen, Chitambar, Duan, Ji and Winter \cite{ChenRank}.
\item Under a stochastic separable operation with a fixed mixed auxiliary state, it suffices to recover the target on the system and the prescribed auxiliary on their respective marginals. The conclusion holds for limits of normalized successful outputs, even if the success probabilities tend to zero. We apply and rederive a mixed-to-pure reduction from \cite{Network}.
\item One may correlate the weights of different shared labels. For instance two disjoint triples may share binary labels $a,b$ with positive joint probabilities
\[
                  \frac18\begin{pmatrix}3&1\\1&3\end{pmatrix}.
\]
Give their joint basis word the positive square root of the corresponding probability. All six local marginals are maximally mixed. This target admits all three cancellations even though it is entangled across the split between the triples.
\end{enumerate}

The last example is a special case of a criterion involving integer relations among support words. A further class allows the possible pairs $(a,b)$ to form an arbitrary bipartite graph carrying positive edge weights with uniform marginals on both sides. In that setting long cycles can be essential.

\subsection{A strict degeneration}

The first two conclusions of Theorem~\ref{main} concern genuinely different sets of sources. In four binary spaces take the unnormalized tensor
\[
 X=\ket{0000}+\ket{1111}+\ket{0011}.
\]
Act at site 1 by $\operatorname{diag}(1,t^{-1})$ and at site 4 by $\operatorname{diag}(1,t)$, for $t>0$. Only the last summand changes, acquiring coefficient $t$. Upon rescaling, the limit is $\Delta_I(2)$. Yet the flattening across $13\mid24$ has rank three for $X$ and rank two for the target. Each one-site rank of the target is two, so an exact conversion would use four invertible maps and preserve the rank across $13\mid24$. This is impossible. Theorem~\ref{main} shows that no finite catalyst can make this degeneration exact.

\subsection{Context and distinction from prior work}

The dependence on the chosen conversion relation already appears for bipartite systems. Deterministic transformations by local operations and classical communication obey the majorization criterion of Nielsen \cite{Nielsen}. In that setting Jonathan and Plenio discovered catalytic enhancement \cite{JP}. Probabilistic local filters permit a different comparison, governed for pure bipartite tensors by matrix rank. For three qubits the distinction between invertible equivalence and one-way convertibility is fundamental in the work of D\"ur, Vidal and Cirac \cite{DVC}. Exact and asymptotic multipartite comparisons were studied by Bennett et al.\ \cite{Bennett}. For simultaneous transformations see Neven et al.\ \cite{Neven}, and for the roles of correlations, precision and dimension see the review \cite{Datta}.

The relation of stochastic catalysis to tensor rank is developed in \cite{ChenRank}. Restrictions and degenerations also arise in algebraic complexity, with asymptotic questions going back to Strassen \cite{Strassen}. The difference between grouping factors and treating all tensor factors as separate matters for statements about multiplication \cite{Rank}. For intermediate forms of degeneration see \cite{Partial}. Hypergraph products of shared resources occur in the study of CAT ensembles \cite{GPPS}, GHZ distillation \cite{VranaGHZ} and tensor surgery \cite{Surgery}. Distillation rates and rank exponents involve sequences of formats. The statements here compare finite tensors in a specified format.

Three previous results delimit the present problem.

\begin{itemize}
\item The cancellation and counterexample theorems of \cite{Three} concern arbitrary three-party targets and the failure of general cancellation in higher order. Its Proposition~5.1 supplies the orbit dimension estimate used for exact restriction below. Its proof of the three-party result uses a deformation of an auxiliary completely positive map. We use strictly positive contractions adapted to the target support.
\item In \cite[Theorem~1.1]{Network} both endpoints are networks. There one can recover the edge sizes under a dimension budget, including in positive characteristic for the algebraic questions. Section~10 of that paper cancels a common \emph{network} in an isomorphism of arbitrary tensors. Here the borrowed tensor is arbitrary and the \emph{target} is the network. The finite-cycle argument of \cite[Theorem~1.2]{Network} will be used with this new target theorem.
\item The restriction problems in \cite{Universal} include catalyst spectra of pencils, where a change of format is central. The symmetry and exact-return questions in \cite{Pineda} include multiplication tensors and constraints on inactive parties. Our argument uses a precise matching of local dimensions and imposes no symmetry restriction on the local actions.
\end{itemize}

\subsection{Proof strategy}

A minimum moment norm reduces a proposed degeneration to an equality of local unitary classes after replacing the source and auxiliary by minimizing points. The replacement auxiliary need not have the original local ranks.

Next we study the operators at one site that can be moved to another site on a given tensor. The dimension data of the resulting algebras determine the entangled pairs that split off. The product formula for these data works for arbitrary auxiliaries. Balance, required only of the system at this stage, turns the splitting into a unitary one.

After removal of the pairs, central projections give local bases for the target. The same conclusion for the source follows by cancelling dimensions. The squared norms of the coordinate blocks form a nonnegative array. Its isomorphism class can be recovered even after multiplying by the array of an unknown auxiliary. Finally, contractions indexed by coloured cubes have positive values on every nonzero auxiliary. Equality of their values forces the remaining phase differences to factor through individual sites. We give the complete assembly in Section~\ref{assembly}.

\section[Supports and orbit dimensions]{Supports and orbit dimensions}\label{supports}

Let $V=\bigotimes_i V_i$. For a site $i$, denote by $A^{(i)}$ the operator acting as $A$ at $i$ and as the identity elsewhere. We write $X\iso Y$ for equivalence by invertible local maps. Denote the affine orbit by $\mathcal O_X$. Its image under projectivization is the orbit of $[X]$ under the product of special linear groups, since a nonzero complex determinant has roots of every positive integer order.

\subsection{Forms of closure}

For nonzero $X,Y$ in the same format, the following conditions agree.
\begin{enumerate}
\item $Y$ lies in the Euclidean closure of $\mathcal O_X$.
\item $Y$ lies in its Zariski closure.
\item $[Y]$ lies in the closure of the projective orbit, in either topology.
\item A sequence of products of arbitrary local matrices sends $X$ to a sequence converging to $Y$.
\end{enumerate}
Indeed, a complex algebraic orbit is constructible, and the complex points of a nonempty Zariski open subset of an irreducible variety are dense for the Euclidean topology. These standard facts about algebraic maps and group actions give the equality of closures \cite{Borel,Shafa}. To pass from projective convergence to vector convergence, use a linear functional taking value one on $Y$ and divide nearby representatives by its value. The required scalar can be applied at one site. Finally the invertible matrices are dense in all square matrices. At each step approximate the product image to within the reciprocal of the step number. No uniform bound on operator norms is needed for this last argument.

Orbit closures are invariant under the acting group. Consequently
\begin{equation}\label{nested}
             X\degto Y\quad\Longrightarrow\quad
             \overline{\mathcal O_Y}\subseteq\overline{\mathcal O_X}.
\end{equation}
In particular degeneration is transitive. Taking tensor products of approximating maps shows that it is preserved by grouped products. This last implication gives all the reverse directions in \eqref{deg}--\eqref{lu} when combined with the corresponding elementary observations for maps and unitaries.

\subsection{Local supports}

Define $S_i(X)$ to be the image of the linear flattening
\[
                   \Big(\bigotimes_{j\ne i}V_j\Big)^*
                              \longrightarrow V_i
\]
given by contraction against $X$. Its dimension is the local rank $s_i(X)$. The tensor belongs to $\bigotimes_i S_i(X)$, as one sees by completing bases of these spaces. Equivalently $S_i(X)$ is the range of the reduced matrix obtained by tracing $XX^*$ over the other factors. Call $X$ \emph{concise} if $S_i(X)=V_i$ for all $i$. Then
\begin{equation}\label{faith}
      \End(V_i)\longrightarrow V,\qquad A\longmapsto A^{(i)}X
\end{equation}
is injective. In fact, its kernel consists exactly of the operators vanishing on $S_i(X)$.

The grouped flattening is the tensor product of the two flattenings up to reorderings. Thus
\begin{equation}\label{suppmult}
 S_i(X\bp C)=S_i(X)\otimes S_i(C),\qquad
 s_i(X\bp C)=s_i(X)s_i(C).
\end{equation}
Ranks cannot increase under a product of linear maps or its limit. For the latter assertion use the closed conditions given by minors.

\begin{lemma}[Compression]\label{compression}
Suppose $Y$ is concise and $X$ has the same format. If $X\bp C\degto Y\bp C$, then $X$ is concise. For the exact transformation $X\bp C\rest Y\bp C$, restriction to the local supports gives an isomorphism
\[
                X\bp C'\iso Y\bp C',
\]
where $C'$ is $C$ written in orthonormal bases of its local supports. A local unitary equivalence restricts to a local unitary equivalence.
\end{lemma}

\begin{proof}
At site $i$ cancel $s_i(C)>0$ from the rank inequality and use $s_i(Y)=\dim V_i$. In an exact transformation the local operator maps the input support onto a space containing the output support. Both supports now have the same dimension. Hence the restriction is invertible onto the output support. If the operator was unitary, the restriction is isometric as well.
\end{proof}

The lemma deliberately makes no assertion that the maps in a degenerating sequence carry the initial supports exactly onto the limiting ones. When square local maps on smaller supports are desired, one may include the input supports and project onto the output supports, obtaining convergence after compression. The compressed maps may be singular.

\subsection{An orbit dimension estimate}

We recall the tangent-space comparison of \cite[Proposition~5.1]{Three}. It will allow us to prove a cancellation theorem for exact restriction by proving one for degeneration. This use of dimension compares two \emph{different} systems before and after tensoring. It does not require knowing the stabilizer of either product explicitly.

For $Z\ne0$ let
\[
 L_i(Z)=\{A^{(i)}Z:A\in\End(V_i)\},\qquad
 J(Z)=\bigcap_i L_i(Z),\quad \delta(Z)=\dim_\C\mathcal O_Z .
\]
The line through $Z$ lies in $J(Z)$. Differentiating the action, using smoothness of algebraic group orbits in characteristic zero \cite{Borel}, gives
\begin{equation}\label{orbitdim}
                       \delta(Z)=\dim\sum_i L_i(Z).
\end{equation}
After the canonical rearrangement of factors,
\begin{equation}\label{Lprod}
                  L_i(Z\bp C)=L_i(Z)\otimes L_i(C).
\end{equation}
Indeed, $\End(V_i\otimes U_i)$ is linearly spanned by tensor products of matrices on the two spaces.

\begin{proposition}[Persistence of strict drops]\label{drop}
If $X\degto Y$ and $C\ne0$, then
\[
 \delta(X\bp C)-\delta(Y\bp C)
       \ \ge\ \dim J(C)\big(\delta(X)-\delta(Y)\big).
\]
In particular $X\degto Y$ and $X\bp C\iso Y\bp C$ imply $X\iso Y$.
\end{proposition}

\begin{proof}
Choose a complement $M$ of $J(C)$ in the whole tensor space of $C$. Every $L_i(C)$ has the decomposition
\[
                L_i(C)=J(C)\oplus M_i,\qquad M_i=M\cap L_i(C).
\]
Equations \eqref{orbitdim} and \eqref{Lprod} give the identity
\[
          \delta(Z\bp C)=\delta(Z)\dim J(C)+
                     \dim\sum_i L_i(Z)\otimes M_i.
\]
The second term is the rank of a matrix whose columns are $A^{(i)}Z\otimes m$ for matrix units $A$ and fixed basis vectors $m$ of $M_i$. This rank is constant on $\mathcal O_Z$, since $L_i(gZ)=gL_i(Z)$ for a local $g$. It cannot increase at a point in the closure. Subtraction therefore gives the desired inequality.

The group is connected and its orbit is open in its irreducible closure. The complement has strictly smaller dimension. If $Y$ belongs to this complement, then its whole orbit does as well, giving $\delta(Y)<\delta(X)$. The inequality contradicts equivalence of the two products.
\end{proof}

For later use define cancellation at a tensor $Y$ for a relation to mean that the forward implication in the corresponding line of Theorem~\ref{main} holds with $G$ replaced by $Y$, for all same-format $X$ and all nonzero finite $C$.

\begin{corollary}\label{exactfrom}
Cancellation for degeneration at a concise $Y$ implies cancellation for exact restriction at $Y$.
\end{corollary}

\begin{proof}
An exact catalytic restriction gives a catalytic degeneration. Hence $X\degto Y$. By Lemma~\ref{compression} the products with the compressed catalyst are isomorphic. Apply Proposition~\ref{drop} with that catalyst.
\end{proof}

\section[Minimum moment norms]{Moment norms of products}\label{moment}

For a nonzero tensor $Z$, let $\rho_i(Z)$ be its one-site reduced density matrix after unit normalization. We use a dimension-dependent squared norm
\begin{equation}\label{B}
 \begin{aligned}
 B_i(Z)&=d_i\tr\big((\rho_i(Z)-\id_{d_i}/d_i)^2\big)
           =d_i\tr(\rho_i(Z)^2)-1,\\
 B(Z)&=\sum_i B_i(Z),\\
 b(Z)&=\min\{B(A):[A]\in\overline{\GL\cdot[Z]}\}.
 \end{aligned}
\end{equation}
Here and below $\GL$ in an orbit denotes the product of the local general linear groups in the format at issue. The minimum is attained by continuity and projective compactness. Call a tensor balanced if $B=0$. Thus every marginal is proportional to the identity. Every balanced tensor is concise. We write $Z_*$ for any unit tensor attaining the minimum in \eqref{B}.

The particular factors $d_i$ allow the lifts of two independent infinitesimal operations to be orthogonal and isometric on the product. The minimum over an orbit closure is important. Minimizing over the unitary orbit alone would keep all the terms of $B$ unchanged.

\subsection{Two moment-map facts}

We give the conventions for the two results we use from moment-map theory. For background on minimum vectors and geometric invariant theory see \cite{KN,GIT}. The marginal description is also used in the study of entanglement polytopes \cite{Walter} and tensor scaling \cite{Scaling}.

Use traceless Hermitian generators $A=(A_i)$ with
\[
            \langle A,D\rangle_d=\sum_i\frac{\tr(A_iD_i)}{d_i},
            \qquad \widehat A=\sum_i A_i^{(i)}.
\]
In product eigenbases let $m_Z(A)$ be the least eigenvalue of $\widehat A$ on whose eigenspace $Z$ has nonzero projection. Equivalently it is the least sum of local eigenvalues on occupied coordinates. Degenerate eigenvalues give no basis dependence.

\begin{proposition}[Moment minimum and weights]\label{grs}
All minimizing points $[Z_*]$ for a fixed $Z$ belong to one local unitary orbit. Moreover
\begin{equation}\label{dual}
                  \sqrt{b(Z)}=\max_{\norm A_d\le1} m_Z(A).
\end{equation}
\end{proposition}

\begin{proof}
Apply Georgoulas, Robbin and Salamon \cite[Theorems~6.5 and 12.1]{GRS} to the projective space of the tensor representation of $K=\prod_i\SU(d_i)$. This is a compact K\"ahler manifold with Hamiltonian $K$-action extending to a holomorphic action of its complexification. The chosen inner product is invariant under conjugation. The projective complexified orbit is the projective local general linear orbit. Factors with $d_i=1$ may be removed and, if none remain, the assertions hold directly.

In the expectation normalization the moment pairing with a Hermitian generator is
\[
  \frac{\langle Z,\widehat A Z\rangle}{\norm Z^2}
   =\sum_i\tr(\rho_i(Z)A_i)
   =\left.\frac{d}{dt}\log\norm{\exp(t\widehat A)Z}\right|_{t=0}.
\]
With skew-Hermitian Lie algebra elements this means identifying the element whose complexified exponential acts by $\exp(t\widehat A)$ with $A$. A common scaling of the projective symplectic form scales the moment norm and weights together. With the above normalization the vector representing the functional has entries $d_i\rho_i-\id_{d_i}$. Its squared norm is exactly $B(Z)$. No component in the scalar direction occurs because each $A_i$ is traceless.

The second Ness uniqueness theorem, Theorem~6.5 in \cite{GRS}, is a statement about minima in the entire orbit closure. It applies whether or not the minimum vanishes. It gives the first assertion on projective space, and scalar phases lift it to the unit sphere with local unitaries.

To check the sign in the second assertion, write $Z=\sum_\lambda Z_\lambda$ in the spectral decomposition of $\widehat A$. Then
\[
 \frac{d}{dt}\log\norm{\exp(-t\widehat A)Z}
 =-\frac{\sum_\lambda\lambda e^{-2t\lambda}\norm{Z_\lambda}^2}
         {\sum_\lambda e^{-2t\lambda}\norm{Z_\lambda}^2}
 \longrightarrow -m_Z(A).
\]
Thus the weight for the opposite generator is $-m_Z(A)$. The infimum of the weights on the unit sphere is at least $-\sqrt{b(Z)}$ by Theorem~12.1(iii) of \cite{GRS}. If $b(Z)>0$ the point is moment-map unstable and parts (iv) and (vi) give equality and attainment. When $b(Z)=0$, taking the zero generator gives the required maximum on the closed ball.
\end{proof}

It follows that $b_i(Z)=B_i(Z_*)$ is well defined at each site, even if there are several different sequences realizing the minimum. We keep the ambient dimensions in this definition. In particular we do not discard a zero eigenvalue of a marginal of $Z_*$.

\subsection{Lower and upper bounds}

\begin{theorem}[Product inequality]\label{product}
For any nonzero $X,C$ on the same set of sites,
\begin{equation}\label{bounds}
 b(X)+b(C)\le b(X\bp C)
       \le b(X)+b(C)+\sum_{i\in I} b_i(X)b_i(C).
\end{equation}
If at each site at least one of $b_i(X),b_i(C)$ is zero, the lower bound is an equality and $X_*\bp C_*$ is a minimizing vector.
\end{theorem}

\begin{proof}
Write $d_i,h_i$ for the system and auxiliary dimensions. Let $A$ and $D$ attain \eqref{dual} for $X$ and $C$ respectively. For $u,v\ge0$ with $u^2+v^2=1$ put
\[
        E_i=u A_i\otimes\id_{h_i}+v\id_{d_i}\otimes D_i.
\]
Both summands are traceless. The mixed trace is $\tr(A_i)\tr(D_i)=0$, so
\begin{align*}
 \sum_i\frac{\tr E_i^2}{d_ih_i}
 &=u^2\sum_i\frac{\tr A_i^2}{d_i}
   +v^2\sum_i\frac{\tr D_i^2}{h_i}\le1.
\end{align*}
Use tensor products of eigenbases at each grouped site. Every pair of occupied coordinates gives one occupied coordinate of the product, with no collisions, and these are all the occupied coordinates. The independent minima add, giving
\[
 m_{X\bp C}(E)=u\sqrt{b(X)}+v\sqrt{b(C)}.
\]
Maximizing on the nonnegative quarter-circle and applying \eqref{dual} proves the lower bound. This uses only a subspace of all permitted generators on the grouped spaces.

Choose sequences approaching the two minima independently and take their grouped product. Then $X_*\bp C_*$ belongs to the projective orbit closure of the product. Since the normalized one-site reduced matrices are tensor products,
\begin{equation}\label{purity}
            1+B_i(X_*\bp C_*)=(1+b_i(X))(1+b_i(C)).
\end{equation}
Summing proves the upper bound and the assertion about equality.
\end{proof}

The upper bound can be attained with a nonzero cross term. For a fully decomposable tensor, the projective orbit is already closed and every marginal is pure. Thus $b_i=d_i-1$. Two such tensors attain the upper bound at every site. The lower bound is attained for a balanced factor paired with an arbitrary tensor. This second equality case is what permits a catalyst with positive minimum norm.

\subsection{Reduction to a compact-group problem}

By \eqref{nested}, $X\degto Y$ implies $b(X)\le b(Y)$. In particular the order of the inequality is reversed relative to the usual local-rank inequalities. The combination of this monotonicity with \eqref{bounds} gives the following statement.

\begin{theorem}[Reduction at a balanced target]\label{reduce}
Let $X,Y$ have equal formats and let $Y$ be a balanced unit tensor. If $X\bp C\degto Y\bp C$, then $b(X)=0$ and, for every choice of minimizing vectors,
\begin{equation}\label{minimumlu}
                     X_*\bp C_*\lu Y\bp C_*.
\end{equation}
Conversely, if $b(X)=0$ and \eqref{minimumlu} holds, then $X\bp C_*\degto Y\bp C_*$.
\end{theorem}

\begin{proof}
The inequalities read
\[
 b(X)+b(C)\le b(X\bp C)\le b(Y\bp C)=b(C).
\]
Nonnegativity gives $b(X)=0$. The product of the source minima is a minimum in the source closure. The product $Y\bp C_*$ is a minimum in the target closure, hence belongs to the source closure and attains the same value there. Apply Proposition~\ref{grs}. Conversely, tensor the degeneration $X\degto X_*$ with the identity on $C_*$ and finish with the local unitaries of \eqref{minimumlu}.
\end{proof}

The converse concerns a possibly different catalyst. We will only need the forward direction. The statement identifies precisely where local unitary cancellation is needed. We may first replace the arbitrary source by a balanced one, but have no balance information about $C_*$.

\section[Loss of rank]{Loss of rank at a minimizing point}\label{loss}

We give an example where the auxiliary is concise before minimization and nonconcise afterwards. This also illustrates how a least-weight certificate can compute a minimum without knowing the whole orbit closure.

Take thirteen binary sites. Site 0 is distinguished. Divide the other twelve into three blocks of four, on each of which we use the unit vector
\[
 W=\tfrac12\big(\ket{1000}+\ket{0100}+\ket{0010}+\ket{0001}\big).
\]
The sites in different blocks are distinct. Set
\[
 T_0=\ket0\otimes W\otimes W\otimes W,\qquad
 T_1=\ket1\otimes\ket{0}^{\otimes12},\qquad C=T_0+T_1 .
\]
Every site sees both symbols, and the two slices at each site are orthogonal. Indeed, any two distinct occupied words differ in at least two coordinates. Thus $C$ is concise. Sending $\ket1$ to $t\ket1$ at site 0 and letting $t$ tend to zero shows $C\degto T_0$.

\begin{proposition}\label{rankexample}
In this format $b(C)=4$, and every minimizing point has local rank one at site 0.
\end{proposition}

\begin{proof}
The first marginal of $T_0$ is pure. At each other site it is $\operatorname{diag}(3/4,1/4)$. Thus
\[
   B(T_0)=1+12\left(2\left((3/4)^2+(1/4)^2\right)-1\right)=4.
\]
Take the tuple $A_i=2\rho_i(T_0)-\id_2$. Its norm is two. At site 0 the weights are $1,-1$. At every other site they are $1/2,-1/2$. Every occupied word of $T_0$ has weight $1+3(3/2-1/2)=4$, whereas the word of $T_1$ has weight $-1+12/2=5$. Therefore
\[
                     m_C(A/2)=2.
\]
Proposition~\ref{grs} gives $b(C)\ge4$, proving equality. Its uniqueness assertion shows that all minima have the same local ranks as $T_0$.
\end{proof}

For this example, compressing the minimum to its supports and recalculating $B$ would remove the first contribution, changing its value from four to three. The equality of the two moment minima in Theorem~\ref{reduce} must first be proved in the original spaces. Only afterwards may one restrict the resulting unitaries to supports. The local rank lost by $C_*$ is the same on both sides.

A second feature is the need for a minimum in a \emph{projective} closure. In the example all occupied weights of $A$ on $C$ are strictly positive. The product of the local maps $\exp(-tA_i)$ has determinant one at each site and sends $C$ to zero in the affine space. Its leading component after rescaling is $T_0$. A method that simply substituted the zero vector for the auxiliary could not support a cancellation argument.

\subsection{The order of the two reductions}

For future reference, let $Y$ be a concise balanced unit tensor for which one knows
\begin{equation}\label{balancedtest}
   B(Z)=0,\quad Z\bp D\lu Y\bp D,\quad D\ne0
              \quad\Longrightarrow\quad Z\lu Y
\end{equation}
in the format of $Y$. It suffices to prove this test for concise $D$. Indeed \eqref{suppmult} allows the unitaries to be restricted to the supports of $D$, using that $Z$ and $Y$ are concise. Theorem~\ref{reduce} and \eqref{balancedtest} give $X\degto X_*\lu Y$, establishing cancellation for degeneration. Then Corollary~\ref{exactfrom} gives exact cancellation. For the local unitary version with arbitrary unit $X$, equality of the purities of the product marginals gives
\[
    \tr(\rho_i(X)^2)\tr(\rho_i(D)^2)
       =\frac1{d_i}\tr(\rho_i(D)^2).
\]
The common auxiliary purity is positive. Equality in the minimum-purity bound forces $\rho_i(X)=\id_{d_i}/d_i$. Now \eqref{balancedtest} applies directly.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[>=Stealth,box/.style={draw=ink,rounded corners=2pt,minimum height=9mm,minimum width=32mm,fill=ink!3},font=\small]
\node[box] (x) at (0,0) {$X\bp C$};
\node[box] (y) at (6,0) {$Y\bp C$};
\node[box] (u) at (0,-1.8) {$X_*\bp C_*$};
\node[box] (v) at (6,-1.8) {$Y\bp C_*$};
\node[box,fill=sea!7] (a) at (0,-3.6) {$X_*$};
\node[box,fill=sea!7] (b) at (6,-3.6) {$Y$};
\draw[->,thick] (x)--node[above]{degeneration} (y);
\draw[->,thick] (x)--node[left]{minimize} (u);
\draw[->,thick] (y)--node[right]{minimize} (v);
\draw[<->,thick,sea] (u)--node[above]{unitaries} (v);
\draw[<->,thick,sea] (a)--node[above]{unitaries} (b);
\draw[->,thick,clay] (3,-2.0)-- node[right]{test \eqref{balancedtest}}(3,-3.05);
\end{tikzpicture}
\caption{The middle row follows from the weighted product bounds. The bottom row requires a property of the target. The downward implication there holds for the pair of states, without any assertion about factoring the individual unitaries.}\label{reductionfig}
\end{figure}

\section[Transferable operators]{Transferable operators and two-site factors}\label{transfer}

We now work with concise tensors. At two distinct sites $i,j$ consider the algebra
\begin{equation}\label{E}
 E_{ij}(T)=\{A\in\End(V_i):A^{(i)}T=B^{(j)}T
                                  \text{ for some }B\in\End(V_j)\}.
\end{equation}
Write $\tau_{ij}(A)=B$. Conciseness at $j$ makes $B$ unique. The map is linear, and $\tau_{ji}$ is its inverse. For $A,A'\in E_{ij}(T)$ one has
\begin{align*}
       (AA')^{(i)}T
        &=A^{(i)}\tau_{ij}(A')^{(j)}T\\
        &=\tau_{ij}(A')^{(j)}\tau_{ij}(A)^{(j)}T.
\end{align*}
Hence $E_{ij}$ is a unital algebra and $\tau_{ij}$ reverses products. It is one of the algebras arising from moving an endomorphism between two slots of a multilinear object. Related constructions include the nuclei and adjoints in \cite{BMW} and the centers in \cite{HLYZ}. Here only one pair of sites is constrained at a time.

If $S=(\bigotimes_i g_i)T$ for invertible $g_i$, then
\begin{equation}\label{conj}
                E_{ij}(S)=g_iE_{ij}(T)g_i^{-1}.
\end{equation}
The matching operator at $j$ is conjugated by $g_j$. Thus quantities invariant under abstract algebra isomorphism give invariants for arbitrary local changes of basis.

\subsection{A tensor product of algebras}

\begin{lemma}\label{Etensor}
If $T,U$ are concise, then under the canonical identification of matrix spaces,
\[
                 E_{ij}(T\bp U)=E_{ij}(T)\otimes E_{ij}(U).
\]
On pure tensors of operators the transport map is the product of the two transport maps.
\end{lemma}

\begin{proof}
For subspaces $P,P'$ of a finite-dimensional space $V$ and $Q,Q'$ of $U'$ one has
\[
    (P\otimes Q)\cap(P'\otimes Q')
               =(P\cap P')\otimes(Q\cap Q').
\]
Choose bases of $P\cap P'$ and complements in the two spaces. The resulting vectors are independent in $P+P'$ and can be extended to an ambient basis. Do the same for $Q,Q'$. The identity is now a coordinate intersection.

Use the injective map \eqref{faith} to identify $E_{ij}(T)$ with $L_i(T)\cap L_j(T)$ as a vector space, and likewise for the other tensors. Under \eqref{Lprod} the action map at $i$ is the tensor product of the action maps at $i$. The intersection identity proves equality of the two spaces of operators. Matrix multiplication on the grouped space restricts to the ordinary tensor product multiplication. The assertion about transport follows by acting on the two factors separately and using uniqueness.
\end{proof}

\subsection{A numerical invariant of finite algebras}

For a finite-dimensional unital complex algebra $E\ne0$ put
\[
         w(E)=\gcd\{\dim_\C S:S\ \text{a simple left }E\text{-module}\}.
\]
This number is positive. It is the greatest common divisor of the sizes of the matrix blocks of $E/\rad E$, where $\rad$ denotes the Jacobson radical. We use the standard structure theory of finite-dimensional algebras \cite{Lam}. For a concise tensor write $w_{ij}(T)=w(E_{ij}(T))$. Passage to the opposite algebra preserves the sizes of all blocks, so this number is symmetric in the pair.

\begin{lemma}\label{wtensor}
For finite-dimensional unital complex algebras $E,F$,
\[
                       w(E\otimes F)=w(E)w(F).
\]
Consequently $w_{ij}(T\bp U)=w_{ij}(T)w_{ij}(U)$.
\end{lemma}

\begin{proof}
The ideal
\[
          \mathfrak r=\rad E\otimes F+E\otimes\rad F
\]
is nilpotent. Indeed, in any long product of its terms one of the two factors contains enough radical terms to force zero. Modulo this ideal one obtains the tensor product of the two semisimple quotients, a product of full complex matrix algebras. The radical contains every nilpotent ideal and maps into the radical of this quotient, so it equals $\mathfrak r$. If the two lists of block sizes are $(a_s)$ and $(b_t)$, the new list consists of $a_s b_t$ for all pairs. For every prime the minimum exponent among these products is the sum of the two minimum exponents. This gives the formula, and Lemma~\ref{Etensor} gives its tensor version.
\end{proof}

\subsection{What the divisor measures}

We record the algebraic splitting criterion, including its proof for tensors without a balance hypothesis. The two-active-site quiver argument of \cite[Section~10.2]{Network} cancels repeated copies of a tuple. Here we extract the maximal repetition intrinsic to a single tuple. For the unitary version in the next section we will give a second, direct proof.

\begin{proposition}[Splitting a pair]\label{split}
For concise $T$ and $r\ge1$,
\[
       T\iso\Delta_{\{i,j\}}(r)\bp T'
                     \quad\Longleftrightarrow\quad r\mid w_{ij}(T)
\]
where the left side asserts the existence of $T'$ in the residual dimensions.
\end{proposition}

\begin{proof}
Choose a basis of the tensor product of all spaces other than $i,j$. If there are no such spaces, take the singleton basis of $\C$. Regard the coefficient matrices as maps
\[
                       M_\ell: V_j^*\longrightarrow V_i.
\]
A pair $(A,B)$ in \eqref{E} satisfies $AM_\ell=M_\ell B^{\mathsf t}$ for every $\ell$, where the transpose is the algebraic dual map. Hence the endomorphism algebra of the tuple of arrows $(M_\ell)$ is precisely $E_{ij}(T)$, via the pair $(A,B^{\mathsf t})$. One may regard this tuple as a representation of the quiver with two vertices and one arrow between them for every slice.

By Krull--Schmidt \cite{Krause} there is a decomposition of the tuple into pairwise nonisomorphic indecomposable types $P_t$, with multiplicities $m_t$. To see the resulting block sizes directly, take the projections onto the individual summands. Their corners in the endomorphism algebra are local. Indeed the stabilized kernel and image of an endomorphism of an indecomposable give a direct sum decomposition, so each endomorphism is either invertible or nilpotent. This is the Fitting argument, implying that for every element either it or its difference from the identity is invertible. The residue division algebra is $\C$ by finite dimensionality and algebraic closure.

The projections are orthogonal and sum to the identity. They remain primitive and nonzero after taking the semisimple quotient, since the corresponding corners are quotients of local algebras and a nonzero idempotent cannot belong to a nilpotent ideal. Two of the images belong to the same simple block if and only if the corresponding summands are isomorphic. An isomorphism certainly gives equivalent projections. Conversely, inverse corner maps modulo the radical lift to maps whose composites differ from the two identities by nilpotents. Both composites are invertible, so the two maps are isomorphisms. It follows that the quotient has exactly the blocks $M_{m_t}(\C)$.

Thus divisibility by $r$ is equivalent to the tuple being the direct sum of $r$ copies of one tuple. In suitable bases this says that every slice has matrix $\id_r\otimes N_\ell$. Such slices describe exactly a wire of size $r$ tensored with the tensor having slices $N_\ell$, with a scalar normalization absorbed into the latter. An invertible change at the other sites acts by an invertible combination of slices, preserving this form. Therefore a local isomorphism with a split tensor also forces the same divisibility.
\end{proof}

For example, if $I=\{i,j\}$ and $T$ is an invertible matrix of size $q$, there is one arrow and $E_{ij}(T)=M_q(\C)$. Every divisor of $q$ can be split. In contrast a diagonal label shared by three or more sites has a commutative algebra on any participating pair. Its simple modules have dimension one regardless of the size of that diagonal. The next section makes this distinction intrinsic to the normalized state.

\section[Unitary extraction]{Unitary extraction of all wires}\label{wires}

An arbitrary change of bases in Proposition~\ref{split} could destroy the orthogonality needed for analysing phases. In the balanced case a norm identity prevents this problem.

\begin{lemma}[Transport of adjoints]\label{adjoint}
If $T$ is a unit tensor with maximally mixed marginals at $i,j$, then $E_{ij}(T)$ is closed under the adjoint and $\tau_{ij}$ preserves the adjoint.
\end{lemma}

\begin{proof}
The specified marginals ensure conciseness at the pair. For any $A$ acting at $i$,
\[
       \norm{A^{(i)}T}^2=\tr(A^*A)/d_i=\norm{(A^*)^{(i)}T}^2.
\]
There is an identical equality at $j$. Suppose $A^{(i)}T=B^{(j)}T=v$. Using an inner product conjugate linear in the first variable and commutation between sites gives
\[
 \left\langle (A^*)^{(i)}T,(B^*)^{(j)}T\right\rangle
  =\left\langle B^{(j)}T,A^{(i)}T\right\rangle
  =\norm v^2 .
\]
Both vectors in the first inner product have norm $\norm v$, so their difference has norm zero. This proves the assertion.
\end{proof}

\begin{proposition}[Unitary splitting]\label{uSplit}
Let $T$ be a balanced unit tensor. If $r\mid w_{ij}(T)$ there are local unitaries exhibiting
\[
                     T\lu\Delta_{\{i,j\}}(r)\bp T'
\]
with $T'$ a balanced unit tensor.
\end{proposition}

\begin{proof}
A finite-dimensional unital star subalgebra of a complex matrix algebra is a direct sum of full matrix algebras, each represented with some multiplicity. One way to see semisimplicity is to note that the radical is adjoint invariant, so an element $A$ in it has $A^*A$ nilpotent and positive, hence zero. In each block one can choose matrix units compatible with the adjoint by identifying the ranges of orthogonal minimal projections by partial isometries. To obtain these isometries, normalize a nonzero map in a corner between two such projections. Its two squared lengths in the two minimal corners are equal scalars, as is seen by multiplying by the map itself. Products through one fixed projection give the full system of matrix units.

By Lemma~\ref{adjoint} this applies to $E_{ij}(T)$. In each simple block of size $m$ use the unital star embedding $M_r\to M_m$ given by $A\mapsto A\otimes\id_{m/r}$. Combining them gives a unital copy of $M_r$ with matrix units $P_{ab}$ on $V_i$. Set
\[
                       Q_{ab}=\tau_{ij}(P_{ba}).
\]
These are matrix units on $V_j$. Reversal of the indices corrects the reversal of multiplication, and Lemma~\ref{adjoint} gives $Q_{ab}^*=Q_{ba}$. The two systems both sum to the identity on their diagonal.

Choose an orthonormal basis of $\im P_{11}$ and transport it by $P_{a1}$ to the other diagonal ranges. This identifies $V_i$ unitarily with $\C^r\otimes V'_i$, taking $P_{ab}$ to the standard matrix unit on the first factor. Use the same construction with $Q$ at $j$, allowing a different multiplicity. In these identifications expand
\[
                  T=\sum_{a,b}\ket a_i\ket b_j\otimes T_{ab}.
\]
The equations $P_{aa}^{(i)}T=Q_{aa}^{(j)}T$ give $T_{ab}=0$ for $a\ne b$. The equations $P_{ab}^{(i)}T=Q_{ba}^{(j)}T$ then yield $T_{bb}=T_{aa}$. Taking $T'=\sqrt r\,T_{11}$ gives the claimed normalized factorization. At each of the two affected sites the marginal is now $(\id_r/r)\otimes\rho_i(T')$ or its analogue at $j$. The other marginals are unchanged. Consequently $T'$ is balanced.
\end{proof}

\subsection{Recovering the sizes}

A wire on $i,j$ of size $r$ has pair algebra $M_r$ on that pair, with transpose as transport. For any other pair one of the sites has dimension one, so only scalars can transfer. Its invariant $w$ is therefore $r$ on the specified pair and one elsewhere.

For $\Delta_e(r)$ with $|e|\ge3$, two participating sites can transport exactly the diagonal operators. Fix the label at a third site to see that changing a basis vector at the first site cannot be matched by an operation on the second. Conversely every diagonal operation can be matched by itself. Thus $w=1$ for this pair, and again an absent site gives only scalars. Lemma~\ref{wtensor} now implies
\begin{equation}\label{networkw}
                       w_{ij}(G)=r_{\{i,j\}}.
\end{equation}

More generally, call a tensor $H$ free of wires if $w_{ij}(H)=1$ for all pairs. Let $W$ be a grouped product of wires and write $Y=W\bp H$, with $H$ balanced and free of wires. Suppose for a balanced $Z$ of the same format and a concise $D$ we have
\[
                      Z\bp D\lu W\bp H\bp D.
\]
The invariance in \eqref{conj} and the product rule imply
\[
            w_{ij}(Z)w_{ij}(D)=w_{ij}(W)w_{ij}(D).
\]
The common factor is a positive integer, even if $D$ is unstable and its algebra has nonzero radical. Divide and apply Proposition~\ref{uSplit} successively. Removing the wire at one pair leaves every other pair invariant unchanged by Lemma~\ref{wtensor}. At every step the residual system tensor remains balanced. After finitely many steps,
\begin{equation}\label{remove}
             Z\lu W\bp Z',\qquad
             Z'\bp (W\bp D)\lu H\bp(W\bp D),
\end{equation}
where $Z'$ and $H$ have identical formats.

The common wire product has simply become part of a larger auxiliary. This is legitimate because the next step allows an arbitrary concise auxiliary. We have made no attempt to cancel a prescribed tensor factor out of the given unitaries. In particular, none of the arguments requires a canonical basis for any of the wire registers of $D$.

\begin{remark}
There is also a way to use the algebraic splitting alone for the degeneration statement. After replacing $Z\lu W\bp Z'$ by $Z\iso W\bp Z'$, the second equivalence in \eqref{remove} becomes an algebraic isomorphism. It gives a degeneration with target $H$ and auxiliary $W\bp D$. Apply Theorem~\ref{reduce} afresh to obtain a balanced $Z'_*$ and an auxiliary minimum. Cancellation in the compact problem then gives $Z'\degto H$. The direct unitary proof has the advantages of keeping $Z'$ balanced and retaining the original auxiliary in the local unitary problem.
\end{remark}

\section[Central projections]{Intrinsic local bases}\label{center}

The pair algebra can have a nontrivial radical when the tensor is unbalanced. For the next step we take the unital star algebra generated by all pair algebras at a site, using the actual Hilbert space adjoint,
\[
          \alg_i(T)=\operatorname{alg}^*
                 \big(\id_{V_i},\, E_{ij}(T):j\ne i\big).
\]
For a single site this means the scalars. Put $\mathcal Z_i(T)=Z(\alg_i(T))$, its center. Let $\mathcal P_i(T)$ denote the set of minimal nonzero projections in this center and put $z_i(T)=|\mathcal P_i(T)|$. We always compress the tensor to its local supports before forming these objects.

Local unitary equivalence conjugates these algebras and transports the projection sets. This follows from \eqref{conj} and the preservation of adjoints. The use of unitaries at this stage is essential. Arbitrary invertible conjugation need not commute with taking adjoints.

\begin{lemma}\label{centermult}
For concise $T,U$,
\begin{align*}
 \alg_i(T\bp U)&=\alg_i(T)\otimes\alg_i(U),\\
 \mathcal Z_i(T\bp U)&=\mathcal Z_i(T)\otimes\mathcal Z_i(U),\\
 \mathcal P_i(T\bp U)&=\{P\otimes Q:P\in\mathcal P_i(T),\
                                            Q\in\mathcal P_i(U)\}.
\end{align*}
In particular $z_i$ is multiplicative.
\end{lemma}

\begin{proof}
By Lemma~\ref{Etensor}, each generator for the left side of the first equality is contained in the right side. Conversely, for every $j\ne i$ the corresponding pair algebra on the product contains $E_{ij}(T)\otimes\id$ and $\id\otimes E_{ij}(U)$. Taking adjoints, linear combinations and products gives both factor algebras and hence their tensor product. With no $j$ the identity holds directly. Each star algebra is a direct sum of matrix algebras. Tensoring two such sums gives one matrix block for each ordered pair of blocks, with unit the corresponding tensor product of the two block projections. This proves the remaining assertions.
\end{proof}

Since the minimal central projections are mutually orthogonal and sum to the identity,
\begin{equation}\label{maxcenter}
               1\le z_i(T)\le\dim V_i.
\end{equation}
Equality on the right means every projection in $\mathcal P_i(T)$ has rank one. Then the algebra at that site consists of all diagonal operators in the basis of these lines. Indeed every member commutes with every such projection, and all the projections themselves are in the algebra. We say the tensor has \emph{rank-one central projections} when this holds at all sites. It follows that every pair algebra is commutative and has only one-dimensional simple modules, so the tensor is free of wires.

\subsection{A useful coordinate criterion}

In a product basis let $\Omega$ be the set of coordinates where the tensor is nonzero. Suppose distinct words of $\Omega$ differ in at least three sites. Then fixing all coordinates outside any pair determines at most one word. Every nonzero two-site slice in this basis is a scalar multiple of a single matrix unit. This condition allows a direct description of \eqref{E}.

\begin{lemma}\label{diagonal}
Let $T$ be concise and satisfy this distance condition. For each pair $i,j$ form a bipartite graph with the alphabet at $i$ on the left and the alphabet at $j$ on the right. Join the two symbols whenever they occur together in some support word. Then $E_{ij}(T)$ consists of diagonal operators whose entries are constant on the left vertices of each connected component.
\end{lemma}

\begin{proof}
For each edge $(a,b)$ choose one word giving it. The corresponding slice of the transport equation reads
\[
                    (A\ket a)\otimes\ket b
                      =\ket a\otimes(B\ket b).
\]
Both basis vectors must be eigenvectors, with equal eigenvalues including the possibility of zero. All symbols occur by conciseness. It follows that $A,B$ are diagonal with the matching constraint along each edge. This is constant on connected components and every such choice solves all the equations.
\end{proof}

Thus the central projections are rank one exactly when at each site the partitions into such components, as the other site varies, jointly distinguish all symbols. For the forward direction, if two symbols are never separated, each generating operator has equal diagonal entries there and this property passes to the entire star algebra. Conversely, intersecting the parts containing a given symbol then singles it out. The projection onto this intersection is a product of diagonal projections from the generating algebras.

For a product $H$ of shared labels on edges of size at least three, two assignments that differ on an edge differ at every site on that edge. The distance condition holds. At a site $i$ any two different symbols differ on some incident edge. Choose $j$ on that edge other than $i$. The common label on the edge is a function of either local symbol, and so is constant on the connected components for this pair. This separates the two symbols at $i$. The reasoning uses only the support. It continues to apply to arbitrary nonzero coefficients on any subset of the assignments, provided every local symbol still occurs.

\subsection{Forcing rank-one blocks on the unknown factor}

Suppose $H$ has rank-one central projections and $Z'$ has the same format. For a concise $D'$ assume
\[
                           Z'\bp D'\lu H\bp D'.
\]
In our use $Z'$ is concise, as also follows from the displayed equivalence by local ranks. Cancelling the positive integer $z_i(D')$ in Lemma~\ref{centermult} gives
\[
                          z_i(Z')=z_i(H)=\dim V_i(H).
\]
Thus $Z'$ also has rank-one central projections. At this point the auxiliary need not have a single local central projection of rank one. For example, a wire by itself has the full matrix algebra at either site, whose only minimal central projection is the identity.

Choose a unit vector on each of the central lines of $Z'$ and of $H$. This gives local bases intrinsic up to permutations and phases. There is still no reason for a supplied unitary on a grouped space to induce a permutation just on the system labels. The next step recovers the system arrays without trying to split that permutation.

\section[Recovering magnitudes]{Weighted relations and magnitudes}\label{weights}

For a unit $T$ define a nonnegative array with one finite set of indices for each site,
\begin{equation}\label{array}
 p_T(P_1,\ldots,P_n)
    =\left\|\left(\bigotimes_{i\in I}P_i\right)T\right\|^2,\qquad
                         P_i\in\mathcal P_i(T).
\end{equation}
Here we choose an ordering of the $n=|I|$ sites for writing tuples. The sum of the entries is one by orthogonality. For unit $T,U$, Lemma~\ref{centermult} gives
\begin{equation}\label{prodarray}
                       p_{T\bp U}=p_T\times p_U
\end{equation}
where $(p\times q)((a_i,b_i)_i)=p((a_i)_i)q((b_i)_i)$. Local unitaries give isomorphisms of these arrays, meaning a bijection on each of the index sets taking entries to equal entries. If all central projections are rank one, \eqref{array} gives the squared absolute values in the corresponding product basis.

The following cancellation principle is a weighted, many-sorted version of the homomorphism method of Lov\'asz \cite{Lovasz}. For weighted graph versions see Cai and Govorov \cite{Cai}. Here indices at different sites are always distinct sorts. Their separation gives a positive comparison count even if many entries of the auxiliary vanish.

\begin{theorem}[Weighted array cancellation]\label{arraycancel}
Let $p,q,h$ be nonnegative arrays on finite nonempty sets with the same list of sorts, and let $h$ have a positive entry. If $p\times h$ and $q\times h$ are isomorphic, then $p$ and $q$ are isomorphic.
\end{theorem}

\begin{proof}
Let $A_i$ be the index sets of $p$. A test $F$ consists of finite vertex sets $F_i$ and a finite multiset of tuples in $\prod_i F_i$. Repetitions and isolated vertices are allowed. For a collection $\phi_i:F_i\to A_i$ write $\phi(t)=(\phi_i(t_i))_i$ and form the sum
\[
             H(F,p)=\sum_{\phi}\ \prod_{t\in F}p(\phi(t)),
\]
where the product takes account of multiplicities. A map into a product is a pair of maps, so
\[
                     H(F,p\times h)=H(F,p)H(F,h).
\]
One positive entry of $h$ gives a constant map at each site such that the product of all weights is strictly positive. If the test has no tuples, all products are one. Thus $H(F,h)>0$ for every test. Cancel to conclude $H(F,p)=H(F,q)$.

Let $H_{\mathrm{inj}}$ denote the same sum over maps injective on each sort. For a family of partitions $\pi_i$ of $F_i$, form $F/\pi$ by identifying the vertices in each part and keeping \emph{every} tuple with its multiplicity. Factoring a map through its kernel partitions gives
\[
                    H(F,p)=\sum_{\pi} H_{\mathrm{inj}}(F/\pi,p).
\]
All terms except that for the discrete partitions have fewer vertices. Induction on the total number of vertices proves equality of the injective sums for $p$ and $q$.

The sizes of corresponding sorts agree by testing a single isolated vertex. Use vertex sets of precisely these sizes and number them. Each injective map is now a tuple of bijections. As the tuple multiplicities range over all nonnegative integers, the equalities of injective sums give equality of all monomial sums on the two lists of arrays obtained by relabelling $p$ and $q$. Fix the numbered array $p$ and write $\mathcal B$ for the finite set of distinct arrays occurring in either list. The polynomial
\[
       R_p(v)=\prod_{\substack{u\in\mathcal B\\ u\ne p}}
                   \frac{\sum_t(v_t-u_t)^2}{\sum_t(p_t-u_t)^2}
\]
equals one at $p$ and vanishes at each other array in $\mathcal B$. Equality of its two sums forces $p$ to appear on the second list. This gives the required isomorphism.
\end{proof}

Both repeated tuples and the use of many sorts have a purpose. Removing duplicate tuples on passing to a quotient would change a weight $a^m$ to $a$. Using a common vertex sort for different sites would invalidate the constant-tuple proof of positivity for a sparse auxiliary supported away from the diagonal.

\begin{corollary}\label{mag}
Let $H$ be a unit tensor with rank-one central projections. Let $Z'$ have its format and suppose $Z'\bp D'\lu H\bp D'$ for a nonzero $D'$. There are orthonormal bases at the sites of $Z'$ in which its coordinate magnitudes coincide with those of $H$ in any prescribed central bases.
\end{corollary}

\begin{proof}
Normalize $D'$ and compress it to its supports. The norm of $Z'$ is one. By the final argument of Section~\ref{center}, both system tensors have rank-one central projections. Apply \eqref{prodarray} and Theorem~\ref{arraycancel} with $h=p_{D'}$. Relabel the central lines of $Z'$ according to the resulting isomorphism and choose unit vectors on them.
\end{proof}

\subsection{Two refinements of the counting step}

First, the tests needed to distinguish two prescribed finite arrays can be bounded without any parameter of $h$. If the sort sizes are $n_i$, let $L=\prod_i n_i!$. There are at most $2L$ arrays in the union of the two lists. The separating polynomial has degree at most $2(2L-1)$. It is enough to use multisets of at most that size and at most $n_i$ vertices of sort $i$, along with the isolated-vertex tests. Passing to kernel partitions never increases the number of tuples.

Second, when the target has $N$ equal nonzero magnitudes, one can avoid interpolation. Replace each array by its zero-one support indicator. Products and isomorphisms of arrays respect this operation. The homomorphism argument up to the injective sums recovers the supports by testing each support against the other. Indeed the identity is an injective map into itself, and injections in both directions imply equality of sort sizes and of the numbers of supported tuples. An injection preserving all supported tuples is then an isomorphism. The number
\[
                          M(T)=\sum_{t}p_T(t)^2
\]
is positive and multiplicative. Thus $M(Z')=M(H)=1/N$. Since $p_{Z'}$ has total mass one on exactly $N$ entries, equality in Cauchy--Schwarz forces every nonzero entry to be $1/N$. This shorter proof suffices for ordinary networks. The weighted argument is useful when different magnitudes convey information about correlations between labels.

\section[Positive contractions]{Strictly positive permutation contractions}\label{contractions}

Let $L$ and $R$ be two finite sets of the same cardinality $m\ge1$. For each site choose a bijection $\sigma_i:L\to R$. Draw one edge of colour $i$ between $v$ and $\sigma_i(v)$ for each $v\in L$. Parallel edges of different colours are allowed. Attach a copy of $T$ at every left vertex and its complex conjugate at every right vertex. Along each edge identify the indices for its colour and sum over the common index. The resulting polynomial in the coordinates and their conjugates is
\begin{equation}\label{perm}
 P_\sigma(T)=\sum_{a}
      \prod_{v\in L} T_{a(v)}
      \prod_{w\in R}\overline{T_{a(w)}} .
\end{equation}
The sum ranges over all assignments of a local symbol to every edge, and $a(v)$ is the tuple of incident symbols in site order. We use the permutation description of unitary invariants, as in \cite{Rains,Vrana,Turner}. We need only the invariance and multiplicativity of the individual contractions.

Indeed, a local unitary at site $i$ contributes an entry and a conjugate entry on each edge of colour $i$. Summing their common index gives the Kronecker delta by orthogonality of the columns. This proves invariance. A grouped index is a pair of indices. Using product bases, the sum in \eqref{perm} for a product splits into two independent sums, so
\begin{equation}\label{permprod}
                     P_\sigma(T\bp U)=P_\sigma(T)P_\sigma(U).
\end{equation}
For general $\sigma$ a nonzero $U$ can give a vanishing contraction. We use special choices for which $P_\sigma(U)$ is strictly positive for every nonzero $U$ of every format.

\subsection{Cycles}

For a bipartition $A\mid B$ of the sites and an integer $m\ge1$, put the sites of $A$ on one matching of a cycle of length $2m$ and the sites of $B$ on the other alternating matching. The contraction is
\[
                      P_\sigma(T)=\tr\big((MM^*)^m\big),
\]
where $M$ is the $A\mid B$ matrix of $T$. To verify the formula, sum first over the $B$ indices in a neighbouring pair of tensors to obtain the entries of $MM^*$ on the $A$ indices. The remaining identifications take the trace of the product. Positivity follows from the existence of a positive eigenvalue of $MM^*$. In unit norm, $P_\sigma(T)$ is the $m$th power sum of the eigenvalues of the reduced matrix on $A$.

\subsection{Coloured cubes}

For an integer $s\ge1$, take the vertices of $\{0,1\}^s$, with $L$ the even vertices and $R$ the odd vertices. Use a function $c:I\to\{1,\ldots,s\}$. For each site $i$ join each even vertex to the vertex obtained by flipping bit $c(i)$. Write $Q_c$ for the contraction. This form of alternating product is related to the cube and octahedron averages in higher-order uniformity arguments \cite{Gowers}. Our summation variables are the indices on the matched edges, and several sites may use one direction.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=.95,thick]
\foreach \a in {0,1}{
 \foreach \b in {0,1}{
  \foreach \d in {0,1}{
   \coordinate (v\a\b\d) at ({3.6*\a+1.1*\d},{2.4*\b+.9*\d});
  }
 }
}
\foreach \a in {0,1}{
 \foreach \b in {0,1}{
  \draw[sea] (v0\a\b)--(v1\a\b);
  \draw[clay] (v\a0\b)--(v\a1\b);
  \draw[ink,dashed] (v\a\b0)--(v\a\b1);
 }
}
\foreach \v in {000,011,101,110}{\fill[ink] (v\v) circle (3pt);}
\foreach \v in {001,010,100,111}{\draw[ink,fill=white] (v\v) circle (3pt);}
\node[anchor=west,font=\small] at (5.4,2.9) {$\bullet\quad T$};
\node[anchor=west,font=\small] at (5.4,2.2) {$\circ\quad\overline T$};
\foreach \y/\col/\num in {1.5/sea/1,.9/clay/2,.3/ink/3}{
 \ifnum\num=3\draw[\col,dashed] (5.6,\y)--(6.4,\y);\else\draw[\col] (5.6,\y)--(6.4,\y);\fi
 \node[anchor=west,font=\small] at (6.5,\y) {axis $\num$};
}
\end{tikzpicture}
\caption{In $Q_c$ each drawn edge represents all sites of its assigned axis. Fixing the indices on the four dashed edges separates the front and back squares into conjugate expressions.}\label{cubeFig}
\end{figure}

\begin{theorem}[Quantitative positivity]\label{positive}
Write $h_i$ for the dimensions of $T$ and $l_a=\prod_{i:c(i)=a}h_i$. Then
\begin{equation}\label{Qlower}
 Q_c(T)\ \ge\ \norm T^{2^s}
                 \prod_{a=1}^s l_a^{(1-2^{a-1})2^{s-a}} .
\end{equation}
In particular $Q_c(T)>0$ when $T\ne0$. Any ordering of the axes can be used for the bound.
\end{theorem}

\begin{proof}
For $s=1$ the expression is the squared norm. For $s>1$, separate the last bit and fix all indices on the edges crossing that bit. In the half with bit zero contract all the remaining edges, obtaining a number depending on the fixed indices. The opposite half gives its conjugate because the parity changes and the other matchings are identical. Thus the full contraction is a sum of squared absolute values.

Retain only those terms for which the common tuple on the sites of colour $s$ is a constant $z$ throughout the first half. The resulting square is the squared modulus of the smaller cube on the slice $T_z$ with those indices fixed. No sign is lost by discarding the other squares. If $a_{s-1}$ denotes the product of dimension factors in the asserted bound for the smaller cube, induction gives
\begin{align*}
 Q_c(T)&\ge a_{s-1}^2\sum_z \norm{T_z}^{2^s}\\
       &\ge a_{s-1}^2\,l_s^{\,1-2^{s-1}}
                            \left(\sum_z\norm{T_z}^2\right)^{2^{s-1}}.
\end{align*}
Here the second inequality is the convex power inequality on $l_s$ nonnegative numbers. The sum inside the parentheses is $\norm T^2$. This is exactly the recursion for \eqref{Qlower}. Empty colour classes contribute a singleton tuple. If all sites have been removed the remaining scalar gives its absolute value to the prescribed power.
\end{proof}

For $s=2$ the inequality gives the familiar lower bound on purity in terms of one side of a cut. Reversing the axes gives the other side. For larger $s$, using different orders can likewise improve the estimate. The crucial point in cancellation is only its strict positivity, with no parameter of the system tensor in the choice of the auxiliary basis.

\subsection{What the cubes measure on an ordinary network}\label{cut}

For a network $G$ of the form \eqref{net}, define its logarithmic cut rank
\[
       L_G(A)=\sum_{\substack{e\cap A\ne\varnothing\\ e\setminus A\ne\varnothing}}
                                       \log r_e\qquad(A\subseteq I).
\]
Indeed a shared label contributes matrix rank $r_e$ if the cut splits it and rank one otherwise. The ranks multiply and the nonzero squared Schmidt coefficients are uniform. Thus $L_G(A)$ also gives the entanglement entropy across that cut, with natural logarithms.

\begin{proposition}\label{cutformula}
For every $s$ and colouring $c:I\to[s]$,
\[
             -2^{1-s}\log Q_c(G)
                  =2^{-s}\sum_{J\subseteq[s]} L_G(c^{-1}(J)).
\]
Consequently the full collection of coloured cube values on ordinary networks contains exactly the same information as all the bipartition ranks.
\end{proposition}

\begin{proof}
For a single edge $e$ let $k=|c(e)|$. Each cube vertex carries one common label at the sites of $e$. The edge identifications force this label to agree along every direction used on $e$. Hence there are $2^{s-k}$ components of vertices on which the label must be constant, each allowing $r_e$ independent choices. Normalization contributes $r_e^{-2^{s-1}}$. Therefore
\[
              Q_c(\Delta_e(r_e))=r_e^{2^{s-k}-2^{s-1}}.
\]
Under a uniformly random subset $J$ of the axes, the edge fails to split with probability $2^{1-k}$, since the $k$ choices are independent fair bits and they must all agree. Taking logarithms gives the asserted formula for one edge. Multiplicativity and additivity extend it to $G$. Conversely take $s=2$ and colour each side of a given cut with one colour. The contraction is the purity $\exp(-L_G(A))$, recovering that cut.
\end{proof}

In particular the cube tests alone could not replace the intrinsic-basis argument. To illustrate this point, consider the example of two lists of triples used in \cite[Section~1]{Network},
\[
 \begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
       135&146&236&245\\
       136&145&235&246 .
 \end{array}
\]
Use binary labels on every triple. Each pair occurs equally often in the two rows, as can be checked by listing the pairs between the groups $\{1,2\},\{3,4\},\{5,6\}$. Each triple crossing a cut has exactly two separated pairs. Thus the cut ranks agree, a special case of the ambiguity studied in \cite{GPPS}. Proposition~\ref{cutformula} gives equality for every coloured cube.

Nevertheless the two tensors are distinguished by the central arrays. In the first row project the supported words onto sites $2,4,6$. The label on $135$ disappears, and the other three are all read, so the projection has size eight. In the second row every label is read by at least one of $2,4,6$, so the projection has size sixteen. These cardinalities are invariant under separate bijections of the local symbol sets. Both tensors have rank-one central projections in the displayed label bases. Corollary~\ref{mag} therefore rules out equivalence even with a common nonzero auxiliary. Theorem~\ref{reduce} rules out both catalytic degenerations as well. The example separates the two tasks of determining which words occur and comparing the phases on an already identified set of words.
\subsection{Termwise equality}

Let $H$ have nonnegative real coordinates in a specified product basis. Write $\Omega$ for its support, and suppose $Z'$ has the same coordinate magnitudes in suitable bases. Thus
\begin{equation}\label{phase}
                    Z'_x=H_x f(x),\qquad
                    f\colon\Omega\to\T=\{z\in\C:|z|=1\}.
\end{equation}
For an assignment $a$ in \eqref{perm} call it admissible when every word $a(v)$ belongs to $\Omega$. Set
\[
               \chi_a(f)=\prod_{v\in L}f(a(v))
                              \prod_{w\in R}f(a(w))^{-1}.
\]
Each admissible assignment has strictly positive weight $p_a=\prod_{v\in L\cup R}H_{a(v)}$. The coordinate expansion yields
\begin{equation}\label{deficit}
      P_\sigma(H)-\Re P_\sigma(Z')
                 =\tfrac12\sum_{a\ \mathrm{admissible}}p_a
                                               |1-\chi_a(f)|^2 .
\end{equation}
This identity uses $1-\Re z=|1-z|^2/2$ on the unit circle.

If $Z'\bp D'\lu H\bp D'$ and $P_\sigma(D')\ne0$, then \eqref{permprod} gives equality of the two system contractions. Every summand on the right of \eqref{deficit} vanishes. In particular $\chi_a(f)=1$ for every admissible assignment in every cycle and every coloured cube. The conclusion is exact even for phases of finite order. No choice of a real logarithm for $f$ was used.

\section[Phase factorization]{Factoring the phases of shared labels}\label{factor}

We first remove phases on the full support of a product of shared labels. This will prove the essential step for Theorem~\ref{main} without any lattice computation. A second proof in Section~\ref{lattice} treats other supports.

Let $\mathcal E$ be a collection of distinct subsets of $I$ of size at least three. Give $e$ the alphabet $A_e=[r_e]=\{1,\ldots,r_e\}$. Put
\[
     \mathcal X=\prod_{e\in\mathcal E}A_e,\qquad
     \mathcal E_i=\{e\in\mathcal E:i\in e\},\qquad
     A(i)=\prod_{e\in\mathcal E_i} A_e .
\]
A word of the full support is given by
\[
          s(x)=(x|_{\mathcal E_i})_{i\in I},\qquad x\in\mathcal X .
\]
This map is injective because every edge has a site reading its label. We will write $f(x)$ for the phase at $s(x)$.

A phase is removable by diagonal unitaries if it has the form
\begin{equation}\label{localphase}
               f(x)=\prod_{i\in I}g_i(x|_{\mathcal E_i}),\qquad
                              g_i:A(i)\to\T.
\end{equation}
The diagonal with entries $\overline{g_i}$ at each site then removes the phase, and every diagonal action has this form. The task is to exclude dependences on collections of labels that cannot be read together at any single site.

\subsection{Assigning axes}

For $J\subseteq\mathcal E$, a common site means an $i$ belonging to every edge of $J$, or equivalently $J\subseteq\mathcal E_i$. For $J=\varnothing$ every site is common. Suppose $J$ has no common site. Use the elements of $J$ as the axes of a Boolean cube, and for each site choose
\[
                            c(i)\in J\setminus\mathcal E_i.
\]
Such a choice is possible at every site. Choose two values for each variable of $J$ and fix the other variables arbitrarily. At a vertex $\epsilon\in\{0,1\}^J$ use the assignment $x^\epsilon$ with the bit $\epsilon_e$ selecting the corresponding value of label $e$.

Across an edge in direction $c(i)$, the assignments differ only in a label that site $i$ does not see. The local symbol at $i$ is therefore unchanged. This gives a single admissible assignment for the contraction $Q_c$, even if some of the two chosen values coincide. Section~\ref{contractions} gives
\begin{equation}\label{alternating}
          \prod_{\epsilon\in\{0,1\}^J}
                  f(x^\epsilon)^{(-1)^{|\epsilon|}}=1
\end{equation}
whenever \eqref{phase} comes from the local unitary equivalence with a common auxiliary. Here $|\epsilon|=\sum_{e\in J}\epsilon_e$.

In fact it suffices to impose \eqref{alternating} for every inclusion-minimal collection $K$ with no common site and every choice of the remaining variables. For $J\supseteq K$ split the large cube into copies of the smaller cube by fixing the bits in $J\setminus K$. Each copy contributes the product for $K$ or its inverse. This gives the equation for $J$.

For a minimal $K$ and each $e\in K$ choose a site $i_e$ common to $K\setminus\{e\}$. This site necessarily misses $e$, and the sites $i_e$ are distinct. Hence $|K|\le |I|$. The total polynomial degree $2^{|K|}$ of the tests needed here is bounded by $2^{|I|}$ regardless of the number of labels.

\subsection{The anchored factors}

Choose a reference assignment $o$. For $L\subseteq\mathcal E$ let $x^L$ agree with $x$ on $L$ and with $o$ off $L$. Define
\begin{equation}\label{anchored}
      f_J(x|_J)=\prod_{L\subseteq J}
                     f(x^L)^{(-1)^{|J|-|L|}}.
\end{equation}
Then
\begin{equation}\label{inversion}
                      f(x)=\prod_{J\subseteq\mathcal E} f_J(x|_J).
\end{equation}
Indeed the exponent of the formal factor $f(x^L)$ on the right is
\[
           \sum_{L\subseteq J\subseteq\mathcal E}(-1)^{|J|-|L|},
\]
equal to one when $L=\mathcal E$ and zero otherwise. This is Boolean-lattice M\"obius inversion in an abelian group \cite{Rota}.

If $J$ has no common site, \eqref{alternating} with the reference and prescribed values gives $f_J=1$, up to inverting both sides. For every nonempty $J$ with a common site choose one such site and assign $f_J$ to it. The factor $f_\varnothing=f(o)$ can be assigned to any fixed site. Multiplying all the factors at each site gives \eqref{localphase}.

\begin{theorem}[Cube criterion]\label{cubet}
A phase on the full assignment set admits \eqref{localphase} if and only if it satisfies the alternating product identities for all minimal collections of edges having no common site, at all values of the other labels. In particular, for a positive tensor on this support, \eqref{phase} and equivalence after adjoining a nonzero auxiliary force local diagonal equivalence in the aligned bases.
\end{theorem}

\begin{proof}
The preceding argument proves sufficiency. For necessity, each $g_i$ omits an axis in a collection having no common site, so its factors at the ends of the corresponding parallel edges cancel in the alternating product.
\end{proof}

\begin{example}[An interaction invisible to pair tests]\label{triple}
On six sites take $e_1=123$, $e_2=345$, $e_3=156$, where the strings denote subsets. Each pair intersects and the triple intersection is empty. For binary labels $a,b,c$ every two-label phase is local, but
\[
                              f(a,b,c)=(-1)^{abc}
\]
has alternating product $-1$ on the three-dimensional cube. Thus the tensor obtained from the uniform positive target by this sign cannot become locally unitarily equivalent to it by any nonzero auxiliary. The obstruction uses eight copies in the contraction, four conjugated. The two tensors are both balanced, so Theorem~\ref{reduce} also excludes a catalytic degeneration from the signed tensor to the positive one. For the last assertion observe that each balanced tensor is its own minimizing representative.
\end{example}

The example shows why a test involving all sites need not follow from tests on pairs of variables. The criterion also handles cases where there are no forbidden collections. If every edge contains a distinguished site, every phase is already a diagonal unitary at that site.

\section[Assembly]{Assembly of the cancellation theorem}\label{assembly}

We state the weighted version so that the ordinary theorem follows by specializing a probability distribution. Use the full label product $\mathcal X$ of Section~\ref{factor}. For any strictly positive probability mass function $p$ on $\mathcal X$ define
\begin{equation}\label{weighted}
              H_p=\sum_{x\in\mathcal X}\sqrt{p(x)}
                    \bigotimes_{i\in I}\ket{x|_{\mathcal E_i}}_i.
\end{equation}
The square roots are positive. Impose the local marginal equations
\begin{equation}\label{localuniform}
     \sum_{\substack{x\in\mathcal X\\x|_{\mathcal E_i}=u}}p(x)
                         =\frac{1}{|A(i)|}
          \qquad(i\in I,\ u\in A(i)).
\end{equation}
No requirement of independence among all labels is imposed. Let $W$ be any grouped product of wires, possibly empty. The local dimensions of $Y=W\bp H_p$ are given by \eqref{natural} combining the wire sizes and the higher labels.

\begin{theorem}[Positive weighted targets]\label{weightedthm}
Suppose \eqref{localuniform} holds. Then $Y=W\bp H_p$ admits cancellation for degeneration, exact restriction and local unitary equivalence. This remains true upon replacing $Y$ by any locally unitarily equivalent tensor. For degeneration and exact restriction the target may also be replaced by any invertibly locally equivalent tensor.
\end{theorem}

\begin{proof}
Distinct assignments in \eqref{weighted} differ at three or more sites. The reduced matrix at each site is therefore diagonal, since two words contributing to an off-diagonal entry would have to agree at every other site. Its diagonal is given by \eqref{localuniform}. This proves balance. Section~\ref{center} gives rank-one central projections for $H_p$ in the displayed bases. In particular the invariant $w_{ij}(H_p)$ is one for every pair. The product $Y$ is balanced as its one-site reduced matrices are products of those of its factors.

We prove \eqref{balancedtest}. Take balanced $Z$ and nonzero $D$ with $Z\bp D\lu Y\bp D$. Both system vectors have norm one and are concise. Normalize and compress $D$. Equation \eqref{remove} gives a balanced unit $Z'$ in the format of $H_p$ and a nonzero $D'=W\bp D$ satisfying
\[
                       Z\lu W\bp Z',\qquad
                       Z'\bp D'\lu H_p\bp D'.
\]
By Corollary~\ref{mag}, in suitable bases of $Z'$ its coordinate magnitudes are precisely those of $H_p$. Every occupied word is therefore a unique assignment, with coefficient $\sqrt{p(x)}f(x)$ for a phase $f(x)$. All the cube contractions of $D'$ are nonzero by Theorem~\ref{positive}. Equations \eqref{permprod} and \eqref{deficit} imply the identities in Theorem~\ref{cubet}, so $Z'\lu H_p$. Tensoring with $W$ gives $Z\lu Y$.

As shown at the end of Section~\ref{loss}, \eqref{balancedtest} implies all three cancellation statements. The changes of target representative in the theorem follow by composing the maps at the output with the prescribed local transformation or its inverse, leaving the auxiliary alone.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
Separate the factors of \eqref{net} into pairs and edges of size at least three. The latter give \eqref{weighted} for the uniform distribution on the product of their label sets. Every restriction to the incident labels at a site is uniform. Apply Theorem~\ref{weightedthm}. If there are no higher labels, $\mathcal X$ is a singleton and $H_p$ is the scalar unit. When there is only one site all dimensions of the network are one, and the same conclusion follows by scalar operations.
\end{proof}

\subsection{A recognition criterion at a minimum}

The proof also describes a finite list of conditions on a given minimizing vector, without reference to an auxiliary. This is useful when the minimum has been found by another method.

\begin{corollary}\label{recognition}
Let $X$ have the same format as $Y=W\bp H_p$ in Theorem~\ref{weightedthm}. Fix any minimizing unit $X_*$ and any order of the pairs. The relation $X\degto Y$ holds precisely under the following conditions.
\begin{enumerate}
\item $b(X)=0$ and $w_{ij}(X_*)=w_{ij}(W)$ for all pairs.
\item Extract the specified wires unitarily from $X_*$ in the chosen order. The remaining tensor $Z'$ has rank-one central projections and $p_{Z'}$ is isomorphic to the squared coordinate array of $H_p$.
\item In the resulting aligned central bases the phase satisfies the minimal cube identities of Theorem~\ref{cubet}.
\end{enumerate}
In the forward direction every permissible extraction and every magnitude alignment work.
\end{corollary}

\begin{proof}
If $X\degto Y$, then $Y$ itself is a minimizing vector. Hence $X_*\lu Y$ by Proposition~\ref{grs}. Apply the argument of Theorem~\ref{weightedthm} with the trivial auxiliary. Only the existence of the displayed factorization in \eqref{remove} entered the remaining proof, so any extraction works. Each alignment of magnitudes gives \eqref{deficit} with the same contraction values, proving the third condition. Conversely, the three tests yield $Z'\lu H_p$ by Theorem~\ref{cubet}, and therefore $X\degto X_*\lu Y$.
\end{proof}

There is no complexity assertion in Corollary~\ref{recognition}. Computing an exact minimum from arbitrary input data is a separate problem. The statement concerns the finite information on that minimum which determines the comparison.

\subsection{A larger-format consequence}

Suppose a tensor $X$ is presented with arbitrary local ambient dimensions and $Y$ is one of the balanced targets above. Interpret degeneration as a limit of products of rectangular maps with the indicated output spaces. If
\begin{equation}\label{rankbudget}
                      \prod_i s_i(X)\le\prod_i s_i(Y),
\end{equation}
then any catalytic degeneration implies the unassisted one. Indeed \eqref{suppmult} forces $s_i(X)\ge s_i(Y)$ separately. Equality in each is forced by \eqref{rankbudget}. Restricting the input to supports and projecting the images onto the target supports gives a square-format problem. Theorem~\ref{weightedthm} applies, and the resulting system maps can be extended to the larger input spaces by zero. The same argument gives exact cancellation for rectangular maps under \eqref{rankbudget}. This explains why an excess of nominal dimensions is harmless when those dimensions are unoccupied.

\section[The support lattice]{An integral criterion for supports}\label{lattice}

The proof of Theorem~\ref{weightedthm} used the full product of labels only to recognize the phases by cube tests. For a sparse support one can ask directly which integral relations are tested by strictly positive contractions.

Let $A_i$ be finite alphabets, let $\Omega\subseteq\prod_i A_i$ be nonempty, and let $F=\bigsqcup_i(\{i\}\times A_i)$ be their disjoint union. With $\mathbf e$ denoting coordinate unit vectors define
\begin{equation}\label{incidence}
    M_\Omega:\Z^\Omega\longrightarrow\Z^F,\qquad
    \mathbf e_x\longmapsto\sum_i\mathbf e_{i,x_i}.
\end{equation}
An integral vector $u$ belongs to $\ker M_\Omega$ exactly when its positive and negative parts have the same multiplicity of every symbol at every site. This is the lattice of integer moves preserving the one-site margins, a setting familiar from conditional sampling and toric models \cite{DS}. Here only generation as an abelian group will be used. There is no requirement of paths through nonnegative tables.

For a phase function $f\colon\Omega\to\T$ set $f^u=\prod_x f(x)^{u_x}$.

\begin{lemma}[Phase characters]\label{characters}
There exist functions $g_i:A_i\to\T$ with $f(x)=\prod_i g_i(x_i)$ on $\Omega$ if and only if $f^u=1$ for every $u\in\ker M_\Omega$.
\end{lemma}

\begin{proof}
The forward implication follows by grouping exponents of each $g_i(a)$. Conversely the homomorphism $u\mapsto f^u$ descends to a character of the image of $M_\Omega$. It extends to $\Z^F$. To see this, choose a Smith basis of the ambient free abelian group in which the image has basis $k_1v_1,\ldots,k_av_a$ for positive integers $k_j$. Assign to $v_j$ any $k_j$th root of the given value on $k_jv_j$, and give the remaining basis vectors value one. Returning to the original basis gives the desired functions as the values on $\mathbf e_{i,a}$.
\end{proof}

For a contraction \eqref{perm} and an admissible assignment $a$ define the vector
\[
            u(a)=\sum_{v\in L}\mathbf e_{a(v)}
                         -\sum_{v\in R}\mathbf e_{a(v)}.
\]
Then $\chi_a(f)=f^{u(a)}$. Every $u(a)$ belongs to $\ker M_\Omega$ since each index is shared by one vertex on either side. Conversely any $u$ in that kernel is obtained by some permutation contraction, with no guarantee of positivity. List the positive and negative occurrences as left and right vertices. Their numbers agree because $I$ is nonempty and all counts at any one site agree. For each site match occurrences of each symbol across the two lists. This constructs all the bijections $\sigma_i$. The zero vector can be obtained by using identical single words on the two sides.

\begin{definition}
Let $\Lambda_+(\Omega)$ be the subgroup of $\ker M_\Omega$ generated by the vectors $u(a)$ obtained from cycles and coloured cubes, with all choices of admissible assignments and all sizes and colourings.
\end{definition}

\begin{proposition}\label{integer}
The following two assertions are equivalent.
\begin{enumerate}
\item $\Lambda_+(\Omega)=\ker M_\Omega$ over the integers.
\item For every nonnegative tensor $H$ of support $\Omega$ and every phase twist $Z_x=H_x f(x)$, equality of all the cycle and coloured cube contractions on $Z,H$ forces $Z$ to be diagonally unitarily equivalent to $H$.
\end{enumerate}
\end{proposition}

\begin{proof}
By \eqref{deficit}, equality of all the indicated values is equivalent to triviality of the character of $f$ on $\Lambda_+(\Omega)$. Thus the first assertion implies the second by Lemma~\ref{characters}. If the subgroup is proper, choose a nontrivial circle character of the nonzero finitely generated abelian group $\ker M_\Omega/\Lambda_+(\Omega)$. Such a character exists by choosing a nontrivial value on a nonzero cyclic summand, including a primitive root of unity for a finite summand. Pull back to $\ker M_\Omega$ and extend to $\Z^\Omega$ as in Lemma~\ref{characters}. Its values on the coordinate vectors give $f$ trivial on all the indicated tests but nontrivial on $\ker M_\Omega$. This contradicts the second assertion.
\end{proof}

This equivalence concerns the sufficiency of a specific family of phase tests. A proper subgroup does not show that a catalyst exists. Other contractions could still separate the tensors. Rational spanning alone would leave a finite-index issue, precisely the one detected by finite-order characters in the proof.

\begin{theorem}[Criterion for a positive support]\label{sparse}
Let $H$ be a balanced unit tensor with rank-one central projections. Suppose that in central bases its coefficients are nonnegative and its support $\Omega$ satisfies
\[
                         \Lambda_+(\Omega)=\ker M_\Omega .
\]
For every product $W$ of wires, $W\bp H$ admits cancellation for all three relations of Theorem~\ref{main}.
\end{theorem}

\begin{proof}
As in Theorem~\ref{weightedthm}, $H$ is free of wires, so \eqref{remove} reduces the balanced test to $Z'\bp D'\lu H\bp D'$. Corollary~\ref{mag} gives a phase twist in central bases. Strict positivity on $D'$ gives equality of the system contractions for every cycle and coloured cube. Proposition~\ref{integer} removes the phase. The last argument of Section~\ref{loss} finishes the proof.
\end{proof}

\subsection{Finite tests and a complete label product}

Equality of the two lattices has a finite witness. A subgroup of $\Z^\Omega$ is finitely generated, and each chosen generator in the subgroup spanned by the tests can be expressed by a finite sum of their vectors with integer coefficients. Collecting these finite sets gives a single finite family of tests. This observation supplies no uniform stopping rule for deciding that the subgroup is proper.

For the full label product of Section~\ref{factor}, Theorem~\ref{cubet} and the reverse argument of Proposition~\ref{integer} show that the minimal cubes alone generate the entire integral kernel. Indeed any phase trivial on them factors at the sites. A proper subgroup would give a character violating that conclusion. Thus the bound $2^{|I|}$ there applies also to the degrees of contractions generating the kernel for that family.

There is a useful extension when $\Omega$ is a subset of the assignments and some reference assignment $o$ satisfies
\[
           x\in\Omega,\quad L\subseteq\mathcal E
                      \quad\Longrightarrow\quad x^L\in\Omega .
\]
Here we identify assignments with their support words. In this case the entire anchored cube at any supported $x$ is available. Equations \eqref{anchored} and \eqref{inversion} still apply pointwise. Each anchored factor depends only on the restriction $x|_J$ on its domain, since all the $x^L$ in its definition have $L\subseteq J$. Extend that function by the value one on unused partial assignments. For any $J$ without a common site, the corresponding cube is admissible, so its factor is one. The remaining factors again split among the sites. This proves integral generation by cubes in this case too. When the support carries a distribution satisfying \eqref{localuniform}, the diagonal criterion of Section~\ref{center} and Theorem~\ref{sparse} give cancellation.

\section[Sparse examples]{Sparse supports and triangles}\label{examples}

\subsection{Two groups with repeated indices}

Partition $I$ into two sets $A,B$ of at least three sites each. Give every site of $A$ an alphabet of size $a$, and every site of $B$ one of size $b$. Let $\Gamma\subseteq[a]\times[b]$ be a bipartite graph without isolated vertices and suppose it carries positive weights $\pi_{uv}$ satisfying
\begin{equation}\label{pi}
              \sum_{v:(u,v)\in\Gamma}\pi_{uv}=\frac1a,\qquad
              \sum_{u:(u,v)\in\Gamma}\pi_{uv}=\frac1b.
\end{equation}
The equations are part of the hypotheses. For instance, an unweighted biregular graph without isolated vertices admits constant weights. Put
\[
    H_\Gamma=\sum_{(u,v)\in\Gamma}\sqrt{\pi_{uv}}\,
        \left(\bigotimes_{i\in A}\ket u_i\right)
        \otimes\left(\bigotimes_{i\in B}\ket v_i\right).
\]

\begin{theorem}\label{graphthm}
Every $H_\Gamma$ satisfying \eqref{pi}, with any product of wires appended, admits cancellation for degeneration, exact restriction and local unitary equivalence.
\end{theorem}

\begin{proof}
The support words have pairwise distance at least three. Each symbol in a group can be read at a second site in the same group. Thus Lemma~\ref{diagonal} gives rank-one central projections. The prescribed weights give balance.

An integer dependency of the support consists of integer edge multiplicities with zero sum at each vertex of $\Gamma$, since the other copies of the index give repeated equations. Orient every positive edge from left to right and every negative edge from right to left, repeating it according to its absolute multiplicity. The resulting directed multigraph has equal indegree and outdegree at every vertex. Any nonempty such multigraph contains a directed cycle, obtained by following outgoing edges until a vertex repeats. Removing a simple directed cycle preserves the degree equality. The process terminates after finitely many removals.

For a cycle of length $2m$, put the corresponding edge words around a cycle contraction in order. Consecutive words agree alternately on the whole group $A$ and the whole group $B$. Use the respective matching for every site in each group, choosing the left vertices of the contraction to correspond to the positive edges. Its vector $u(a)$ is exactly the alternating sum of the edges of that cycle. These vectors therefore generate the integral kernel. Apply Theorem~\ref{sparse}.
\end{proof}

The proof uses cycles of length at most $2\min(a,b)$. Additional edges of the graph do not interfere with the summand for any chosen cycle. In fact each tested moment sums over \emph{all} closed walks of the corresponding length, but \eqref{deficit} allows any one admissible walk to be selected in the equality case.

\begin{example}[A six-cycle]
Let both alphabets be $\Z/3\Z$, and use the edges $(u,u)$ and $(u,u+1)$ for each $u$, all of weight $1/6$. There is no four-cycle in this support graph. The phase condition from its six-cycle is
\[
              \prod_{u=0}^{2} f(u,u)
                         =\prod_{u=0}^{2} f(u,u+1).
\]
A single negative sign on one edge violates the identity. No catalyst can restore local unitary equivalence between this signed tensor and the positive one, even if arbitrary wires are present on both sides. For example, to see the obstruction with the wires still present, use the cycle contraction across $A\mid B$. Its value on the common wire product is positive and cancels, so equality would imply the displayed identity.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[thick]
\foreach \j in {0,1,2}{
 \node[circle,draw=ink,fill=ink!6,inner sep=4pt] (a\j) at (0,{-1.3*\j}) {$\j$};
 \node[circle,draw=ink,fill=sea!6,inner sep=4pt] (b\j) at (4,{-1.3*\j}) {$\j$};
 \draw[sea] (a\j)--(b\j);
}
\draw[clay,dashed] (a0)--(b1) (a1)--(b2) (a2)--(b0);
\node[above=2mm of a0] {$A$};\node[above=2mm of b0] {$B$};
\end{tikzpicture}
\caption{The six-cycle. The solid and dashed edges give the two products in the phase equation. A crossing in the drawing is not a vertex.}
\end{figure}

\subsection{A weighted target outside the ordinary networks}

Take the two triples and the binary distribution in Section~\ref{intro}. Across $A\mid B$ the matrix on the occupied diagonal subspaces is
\[
                      \frac1{\sqrt8}
                      \begin{pmatrix}\sqrt3&1\\1&\sqrt3\end{pmatrix}.
\]
It has rank two. To see that the whole tensor cannot be locally isomorphic to an ordinary network of this format, note that at each site of dimension two exactly one nontrivial edge of size parameter two must be incident in such a network. Thus its nontrivial edges form a partition. For a pair of sites in the same triple the pair algebra in our tensor has dimension two by Lemma~\ref{diagonal}. Across the two triples it has dimension one, since the full bipartite support graph is connected. In a partition network the dimensions are one on different parts, two within any part of at least three sites, and four within a two-site part. The dimensions just calculated therefore force the two triples to be the parts. The corresponding network has rank one across their split, a contradiction. This example separates the positive weighted theorem from a statement involving only changes of bases of ordinary networks.

\subsection{A triangle and additional labels}

For positive integers $a,b,c$ the rectangular matrix multiplication tensor has the coordinate expression
\[
            \sum_{u=1}^a\sum_{v=1}^b\sum_{w=1}^c
                         E_{uv}\otimes E_{vw}\otimes E_{wu}.
\]
We use the trace pairing on the output space, so the tensor represents the trilinear form $(P,Q,R)\mapsto\tr(PQR)$. The index $u$ is shared by sites 1 and 3, the index $v$ by 1 and 2, and $w$ by 2 and 3. Dividing by $\sqrt{abc}$ gives the product of the three wires up to local coordinate permutations \cite{Surgery}. Theorem~\ref{main} therefore applies to arbitrary sources of dimensions $ab,bc,ca$.

This three-party instance is already covered by the closed-orbit comparison in \cite{Three}. The point of recognizing the triangle as a wire product is that further factors can be placed on any overlapping collection of sites, with no three-party restriction on the resulting system or its auxiliary. For example append a label of size $q$ on sites $1,2,4$ and one of size $s$ on $2,3,5$. The natural dimensions are now
\[
                   abq,\quad bcqs,\quad cas,\quad q,\quad s.
\]
For any tensor of precisely these dimensions, a catalyst cannot enable a degeneration to this five-party target that was previously impossible. A source in this statement need not be a matrix multiplication tensor tensored with anything. The comparison gives no estimate for the rank exponent of matrix multiplication.

\section[Powers and simultaneous return]{Common powers and simultaneous return}\label{powers}

The direct-sum argument for deriving a catalytic restriction from a multiple-copy restriction is due to Chen, Chitambar, Duan, Ji and Winter \cite[Lemma~9 and Theorem~10]{ChenRank}. See also \cite{Duan} for multiple copies and catalysis under deterministic transformations. Here the same construction works for a comparison already involving an auxiliary, including in an orbit closure.

For tensors $T_j\in\bigotimes_i V_{ij}$ write $\bigoplus_j T_j$ for the sum of their images in
\[
                         \bigotimes_i\left(\bigoplus_j V_{ij}\right).
\]
In each summand the same $j$ occurs at every site. The larger tensor space also has sectors of different labels at different sites. They have zero coefficient in this definition. In the Hilbert space setting take the summands to be orthogonal. Write $X^m$ for the $m$th grouped power and $X^0$ for the scalar unit.

\begin{lemma}[One-copy conversion with a return]\label{powerlemma}
Let $\preceq$ stand for the direction of conversion in any of $\degto$, $\rest$ or $\lu$. For $X,Y$ of identical formats, $C\ne0$ and $m\ge1$, suppose
\[
                    X^m\bp C\preceq Y^m\bp C .
\]
Then
\[
 X\bp D\preceq Y\bp D,\qquad
 D=\bigoplus_{j=0}^{m-1}
                  \big(X^{m-1-j}\bp Y^j\bp C\big).
\]
\end{lemma}

\begin{proof}
Distribute the extra system factor across the direct sum using the local identifications $V_i\otimes\bigoplus_j U_{ij}\simeq\bigoplus_j(V_i\otimes U_{ij})$. On the input sector labelled $j\ge1$ the tensor has $m-j$ factors $X$ and $j$ factors $Y$ in addition to $C$. These agree with the counts in output sector $j-1$. Use local register permutations. Input sector zero has $X^m\bp C$ and is sent to output sector $m-1$ by the assumed transformation. This gives a permutation of sectors with one specified map on each block. Such maps at each site give a single product operation on the full direct sum. Every occupied sector uses exactly its prescribed blocks.

For a degeneration choose a converging sequence of invertible product actions on input sector zero. Each assembled local matrix is invertible, since the sector permutation is bijective and each occupied local block is square invertible. The remaining terms are fixed and the total output converges. For unitaries all the blocks are unitary on the indicated pairs of orthogonal summands. For restriction no invertibility of the last block is required. When $m=1$ the only block is the given map. The sum defining $D$ cannot vanish because its summands are nonzero and orthogonal.
\end{proof}

\begin{corollary}\label{powerscor}
For $Y$ as in Theorem~\ref{weightedthm} or Theorem~\ref{sparse}, all $m\ge1$ and all $C\ne0$,
\[
                   X^m\bp C\preceq Y^m\bp C
                         \quad\Longleftrightarrow\quad X\preceq Y.
\]
\end{corollary}
\begin{proof}
Use Lemma~\ref{powerlemma} and cancellation at $Y$. The other direction takes powers of the given maps and adjoins the identity.
\end{proof}

In particular the sparse support of $Y^m$ need not be analysed afresh. The conclusion concerns a power of a single source tensor and a power of a single target tensor. It does not assert cancellation at $Y^m$ for an arbitrary, possibly entangled input across the $m$ copies. The proof has no need of such an assertion.

\subsection{Recovering a factor in a tensor product}

Suppose $X_i,Y_i$ are states on a common set of sites, indexed here by $i=1,\ldots,t$, with each $X_i$ in the format of $Y_i$. If
\[
       \big(\mathop{\bp}_{i=1}^t X_i\big)\bp C
          \degto
       \big(\mathop{\bp}_{i=1}^t Y_i\big)\bp C,
\]
and $Y_i\degto X_i$ for $i>1$, it follows that $X_1\degto Y_1$ whenever $Y_1$ admits cancellation for degeneration. Indeed, apply the reverse degenerations to the last $t-1$ output factors. Transitivity gives the comparison at site collection $I$ with a common auxiliary $C\bp X_2\bp\cdots\bp X_t$. The same reasoning works for exact restrictions and unitary equivalence. Without the reverse hypotheses, the total transformation could redistribute resources between factors, so no individual conversion is being asserted in that case.

A related consequence applies to a finite sequence of returned resources. Let $D_0,\ldots,D_{t-1}$ be nonzero tensors in one common format and take indices modulo $t$. If $X\bp D_j\degto Y\bp D_{j+1}$ for each $j$, then $X\bp(\bigoplus_jD_j)\degto Y\bp(\bigoplus_jD_j)$. Choose all sequences along a common integer index and use the cyclic block permutation. The statement again holds for the other two relations. This observation will be useful when the auxiliary vectors arise as a cycle of outcomes of a stochastic operation.

\section[Mixed auxiliary states]{Fixed mixed auxiliary states}\label{mixed}

We now interpret the tensor result for stochastic transformations of pure system states. The basic reduction to a finite cycle is Theorem~1.2 and Sections~5--6 of \cite{Network}. We include the argument to specify the assumptions on limits, support and success probabilities. In particular the pure auxiliary that one obtains can depend on a subsequence.

\subsection{The success branch}

Fix a system input $X$, a system target $Y$, both unit, and an auxiliary density operator $\rho$ on $U=\bigotimes_i U_i$. The input density operator is $\proj X\otimes\rho$ with factors grouped by site. A stochastic separable success operation is a completely positive trace-nonincreasing map with product Kraus operators,
\begin{equation}\label{kraus}
           \Phi(A)=\sum_{\ell=1}^s K_\ell A K_\ell^*,
       \qquad K_\ell=\bigotimes_i K_{i\ell},\qquad
                 \sum_\ell K_\ell^*K_\ell\le \id .
\end{equation}
No condition that the individual local maps respect the distinction between system and auxiliary is imposed. This model includes finite-round local protocols with communication after collecting their successful outcomes, but separable operations may be stronger \cite{LOCC,CD}. The probability of success is $p=\tr\Phi(\proj X\otimes\rho)>0$. Its normalized output is
\[
                     \omega=p^{-1}\Phi(\proj X\otimes\rho).
\]
Write $\omega_{\rm sys}$ and $\omega_{\rm aux}$ for the partial traces. In a limiting transformation take a sequence of such maps and let these marginals converge in trace norm. The trace norm is $\norm A_1=\tr\sqrt{A^*A}$.

\begin{theorem}[Fixed mixed return]\label{mixedthm}
Suppose $X,Y$ are in the same format and $Y$ is a target of Theorem~\ref{weightedthm} or Theorem~\ref{sparse}. Fix input and output auxiliary density matrices $\rho,\sigma$ with common range $S\subseteq U$.
\begin{enumerate}
\item If a normalized successful output has marginals $\proj Y$ and $\sigma$, then $X\rest Y$.
\item If a sequence of normalized successful outputs has marginals tending to $\proj Y$ and $\sigma$, then $X\degto Y$.
\end{enumerate}
In particular, for exact return $\sigma=\rho$ the respective conditions are equivalent to unassisted restriction and degeneration. In the limiting case no positive lower bound on success probability is required.
\end{theorem}

The common-range formulation gives implications even when $\rho$ and $\sigma$ have different spectra. For the converse with exact return one simply leaves the auxiliary unchanged. Each local linear map can be rescaled to have operator norm at most one, and hence realized as a success filter with a complementary failure operation. This rescaling has no effect on the normalized state. For a sequence converging to a nonzero tensor one can omit any initial zero outputs.

\subsection{Keeping the number of branches bounded}

Let $a,b$ be the total dimensions of input and output for the map in \eqref{kraus}. One can use at most $(ab)^2$ product Kraus operators. Indeed, write the Choi matrix \cite{Choi} as the sum of the projectors on the vectorized operators, in the convention that a matrix $K$ corresponds to $\sum_j e_j\otimes K e_j$. Regrouping the paired input-output registers by site gives product vectors. Dividing the Choi matrix by its trace gives a convex combination of unit product projectors in a real affine space of dimension $(ab)^2-1$. The finite-dimensional convex hull theorem \cite[Theorem~17.1]{Rock} expresses the same point as a convex combination of at most $(ab)^2$ such projectors. Rescale and reshape them into product Kraus operators. The Choi matrix determines the map since its blocks are the images of the matrix units. Zero operators can be used as padding.

This argument takes place before dividing by success probabilities. It does not bound the operator norms of the maps obtained by dividing a branch by $\sqrt p$. We will need boundedness only on a smaller subspace fixed by the input density matrix.

\subsection{Compression to the occupied auxiliary space}

Use $s=(ab)^2$ branches for each map, and use a subscript $n$ for the sequence. The exact case can be treated by a constant sequence. Any joint limit point with marginals $\proj Y$ and $\sigma$ equals $\proj Y\otimes\sigma$. In fact its trace against $(\id-\proj Y)\otimes\id$ is zero. Writing the trace as a squared Hilbert--Schmidt norm after applying the projection to the positive square root shows that the range lies in $\C Y\otimes U$. The other marginal now determines the matrix. Compactness gives joint convergence, since the limit point is unique.

Let $r=\dim S$. The restriction of $\rho$ to $S$ is positive definite. For $c\in S$ define
\[
               R_{\ell n}c=p_n^{-1/2}K_{\ell n}(X\bp c).
\]
The output is regarded as a vector in the full system times the auxiliary. Then
\begin{equation}\label{joint}
             \sum_{\ell=1}^s R_{\ell n}\rho R_{\ell n}^*
                               \longrightarrow\proj Y\otimes\sigma .
\end{equation}
Since the trace on the left is one, the least eigenvalue $\eta>0$ of $\rho$ on $S$ gives
\[
              \eta\sum_\ell\norm{R_{\ell n}}_{\rm HS}^2\le1.
\]
Pass to a common subsequence where the finitely many maps converge on $S$, with limits $R_\ell$. The range of each positive summand $R_\ell\rho R_\ell^*$ lies in $\C Y\otimes S$ by \eqref{joint}. Its range is exactly $\im R_\ell$ since $\rho$ is invertible on $S$. There are therefore operators $B_\ell:S\to S$ such that
\begin{equation}\label{reduced}
            R_\ell c=Y\bp B_\ell c,\qquad
            \Psi(\rho)=\sigma,\qquad
            \Psi(A)=\sum_\ell B_\ell A B_\ell^* .
\end{equation}

The subspace $S$ need not factor as a tensor product of local subspaces. A $B_\ell$ need not be a product map, and the convergence of $R_{\ell n}$ does not assert convergence of the local factors of $K_{\ell n}/\sqrt{p_n}$. The construction below uses the original product operators at each finite stage.

\subsection{A cycle in the limit}

Because $\rho,\sigma$ have the same range, there is a constant $\delta>0$ such that $\sigma\ge\delta\rho$ on $S$. Positivity yields $\Psi^m(\rho)\ge\delta^m\rho$ for all $m$. Thus $\Psi$ is not nilpotent. It has a nonzero eigenvalue on the $r^2$-dimensional complex vector space $\End(S)$. By Newton's identities some positive power $k\le r^2$ has nonzero trace. Indeed if all the first $r^2$ power sums of the eigenvalues vanished, the identities would force every nonleading coefficient of the characteristic polynomial to vanish.

For an operator $B$ on $S$ the trace of $A\mapsto BAB^*$ on the matrix space is $|\tr B|^2$, by using matrix units. Thus
\[
 \op{Tr}_{\End(S)}(\Psi^k)
          =\sum_{\ell_1,\ldots,\ell_k}
               \left|\tr(B_{\ell_k}\cdots B_{\ell_1})\right|^2.
\]
Choose a word with nonzero trace. Its product has an eigenvector $c_0$ with eigenvalue $\lambda\ne0$. Define $c_j=B_{\ell_j}c_{j-1}$ for $1\le j\le k$. All these vectors are nonzero, and $c_k=\lambda c_0$. No claim that one of the individual $B_\ell$ has a nonzero eigenvalue is necessary.

By \eqref{reduced}, the product maps $p_n^{-1/2}K_{\ell_{j+1},n}$ take $X\bp c_j$ to vectors tending to $Y\bp c_{j+1}$ for $0\le j<k$. Absorb $\lambda^{-1}$ into a single local factor on the last arrow to close the cycle. In the exact case the same statements are equalities. The cycle construction in Section~\ref{powers} gives a nonzero pure tensor
\[
                            D=\bigoplus_{j=0}^{k-1}c_j
\]
with $X\bp D\degto Y\bp D$, or $X\bp D\rest Y\bp D$ in the exact case. Each local auxiliary dimension is at most $r^2\dim U_i$. We used convergence of finitely many prescribed images here. Singular local maps in the limiting construction are allowed by Section~\ref{supports}.

\begin{proof}[Conclusion of Theorem~\ref{mixedthm}]
Apply the pure cancellation theorem at $Y$ to $D$. For $\sigma=\rho$ the unassisted filters described after the statement give the converse.
\end{proof}

\subsection{A uniform version and a contrasting example}

Fix $S$ and $\eta>0$. If $X$ does not degenerate to $Y$, there is a uniform positive lower bound on
\[
              \max\{\norm{\omega_{\rm sys}-\proj Y}_1,
                            \norm{\omega_{\rm aux}-\sigma}_1\}
\]
over operations with positive success and over $\rho,\sigma$ supported on $S$ with eigenvalues there at least $\eta$. Otherwise take a sequence with both errors tending to zero. The auxiliary matrices have a convergent subsequence with both limits positive definite on $S$. The bound on $R_{\ell n}$ holds with the same $\eta$, so \eqref{joint} passes to the limit with the limiting input matrix in place of $\rho$. The remainder of the proof would give the forbidden degeneration.

A dimension bound alone cannot replace these input assumptions. The following example from the argument of \cite[Section~6]{Network} is different from growing-dimensional unitary embezzlement \cite{Embezzle}. Take local auxiliary spaces $\C\ket0\oplus V_i$, put $u=\bigotimes_i\ket0_i$, and embed $Y$ in the other sector. For $0<t<1$ let
\[
                    \rho_t=(1-t)\proj u+t\proj Y .
\]
Evaluate $X$ on a product covector nonzero on it, select the $V_i$ sectors of the auxiliary and send their contents to the system output. Prepare $u$ on the auxiliary output. This is a product map which, after fixed local rescaling, has success probability proportional to $t$. The output system equals the target and the auxiliary has trace distance in the norm convention above equal to $2t$ from the input. Thus even a product $X$ can achieve these varying-state conditions for an entangled $Y$. For a pure auxiliary vector $\sqrt{1-t}\,u+\sqrt t\,Y$ the same operation gives error $2\sqrt t$, with the input line now moving with $t$.

There is another uniform statement if a positive lower bound on success is imposed. In fixed dimensions let the input auxiliary vary arbitrarily while the desired return is that same state at each stage. If the errors tend to zero and $p_n\ge p_0>0$, then $X\rest Y$. Indeed pass to a convergent subsequence of the input states. By the branch bound and the inequalities $K_{\ell n}^*K_{\ell n}\le\id$, one can also take limits of the full Kraus operators. The set of product matrices including zero is closed, for instance by the rank-one flattening equations after vectorizing each local matrix. Consequently one obtains a separable limiting operation. The success probability stays positive and normalization is continuous. The exact part of Theorem~\ref{mixedthm} applies to its fixed input and output auxiliary state.

\section[Phase stability]{A quantitative estimate for phase errors}\label{quant}

The passage from an arbitrary tensor to its intrinsic bases involved exact algebraic data. We now consider the part of the argument after coordinate magnitudes have been matched. In this setting one can bound how nearly a phase factors into local phases when an auxiliary gives approximate unitary equivalence. The estimate requires neither a stabilizer bound nor a lower bound on the nonzero coefficients of the auxiliary.

For unit tensors $S,T$ of the same format let
\[
       d_{\LU}(S,T)=\min_{u_i\in\mathrm U(V_i)}
                   \left\|\left(\bigotimes_i u_i\right)S-T\right\|.
\]
The minimum exists by compactness. Scalar phases are included. We first record a uniform continuity estimate for the permutation contractions.

\begin{lemma}\label{lip}
For a contraction of the form \eqref{perm} with $m$ vertices on either side and for unit $S,T$,
\[
                   |P_\sigma(S)-P_\sigma(T)|
                              \le 2m\,d_{\LU}(S,T).
\]
\end{lemma}

\begin{proof}
Use invariance to replace $S$ by a closest unitary image. Numbering each side from $1$ to $m$, the contraction is the inner product of two copies of $S^{\otimes m}$ with the tensor factors of one copy permuted independently at each site. The permutation is unitary. Subtract the expression for $T$, change one argument at a time and apply Cauchy--Schwarz. The difference is at most $2\norm{S^{\otimes m}-T^{\otimes m}}$. A telescoping sum changing one tensor factor at a time bounds the latter norm by $m\norm{S-T}$.
\end{proof}

Suppose now $H$ has positive coefficients on the full support of the assignment set in Section~\ref{factor} and norm one. Let $Z_x=H_x f(x)$ in those bases, with $f$ a phase, writing $x$ for its support word. Take any unit auxiliary $D$ on the same sites and put
\[
 \varepsilon=d_{\LU}(Z\bp D,H\bp D),\qquad
            \alpha=\min_{x\in\mathcal X} H_x>0 .
\]
This part of the proof does not require balance. Let $\mathcal K$ be the collection of minimal subsets of $\mathcal E$ having no common site. For each $K\in\mathcal K$ choose one ordering and one colouring $c_K$ as in Section~\ref{factor}, and put $s_K=|K|$. Define
\begin{equation}\label{eta}
 \begin{aligned}
 A_K&=\prod_{a=1}^{s_K}
       \left(\prod_{i:c_K(i)=a}\dim U_i\right)^{(1-2^{a-1})2^{s_K-a}},\\
 \eta_K&=\min\left\{2,\,
    \left(\frac{2^{s_K+1}\varepsilon}
                   {A_K\alpha^{\,2^{s_K}}}\right)^{1/2}\right\}.
 \end{aligned}
\end{equation}
The $U_i$ are the local auxiliary spaces. Their dimensions include any unused coordinates.

\begin{theorem}[Phase stability with aligned magnitudes]\label{phaseestimate}
Under the preceding hypotheses there are phase functions $g_i$ of the incident labels such that, uniformly in $x$,
\begin{equation}\label{uniform}
  \left|f(x)-\prod_i g_i(x|_{\mathcal E_i})\right|
  \le \sum_{\substack{J\subseteq\mathcal E\\ J\text{ has no common site}}}
              \min_{\substack{K\in\mathcal K\\ K\subseteq J}}
                       2^{|J|-|K|}\eta_K.
\end{equation}
The right side also bounds $d_{\LU}(Z,H)$. An empty sum means zero.
\end{theorem}

\begin{proof}
By Lemma~\ref{lip} on the grouped space, multiplicativity and the lower bound \eqref{Qlower},
\[
           |Q_{c_K}(H)-Q_{c_K}(Z)|
                  \le 2^{s_K}\varepsilon/Q_{c_K}(D)
                  \le 2^{s_K}\varepsilon/A_K .
\]
Every supported assignment to the cube contributes a weight at least $\alpha^{2^{s_K}}$ in \eqref{deficit}. Keeping a single term shows that the alternating product on any $K$-cube differs from one by at most $\eta_K$. The trivial bound by two explains the minimum.

For $J$ without a common site, pick a minimal $K\subseteq J$. The anchored product $f_J$ from \eqref{anchored} is a product of $2^{|J|-|K|}$ such alternating products or their inverses. For factors on the unit circle the distance of a product from one is bounded by the sum of the individual distances from one, by telescoping. Inversion preserves these distances. This bounds $|f_J-1|$ by each candidate in the minimum on the right of \eqref{uniform}.

Assign the anchored factors with a common site, including the constant factor, to local phase functions as in the proof of Theorem~\ref{cubet}. Equation \eqref{inversion} and another application of the product estimate prove \eqref{uniform}. After removing the chosen local phases, the squared vector error is an average of the squared pointwise phase errors with weights $H_x^2$. Its square root is at most the same bound.
\end{proof}

\subsection{A gap for a single forbidden interaction}

For a fixed colouring with $s$ axes, suppose a specified admissible cube has weight $p_a$ and phase $\chi_a(f)$. Equations \eqref{deficit} and \eqref{permprod} and Lemma~\ref{lip} give the direct lower bound
\[
       d_{\LU}(Z\bp D,H\bp D)\ge
        \frac{Q_c(D)\,p_a\,|1-\chi_a(f)|^2}{2^{s+1}} .
\]
For Example~\ref{triple}, the eight coefficients in the chosen summand all have magnitude $1/\sqrt8$. Its phase is $-1$. Thus the lower bound becomes
\[
                       \frac{Q_c(D)}{4\cdot 8^4}.
\]
For fixed local auxiliary dimensions Theorem~\ref{positive} gives a common strictly positive lower bound, including for a varying pure auxiliary. There is no contradiction with the example of varying auxiliary vectors in Section~\ref{mixed}. That example uses stochastic filtering with success tending to zero, whereas this estimate uses unitaries.

\subsection{Scope of the estimate}

The stability statement assumes exact alignment of magnitudes on a prescribed assignment support. It gives no perturbation theorem for the ranks of transfer algebras, which may change when a coefficient varies. There is a qualitative compactness observation for arbitrary unit $X$ in the same format as a cancellable $Y$. For a fixed list of auxiliary dimensions and $\delta>0$, consider the pairs of unit vectors $(X,D)$ with $d_{\LU}(X,Y)\ge\delta$. If this set is nonempty, it is compact and the continuous function $d_{\LU}(X\bp D,Y\bp D)$ has positive minimum on it by unitary cancellation. The bound in Theorem~\ref{phaseestimate} makes one part of that assertion explicit. It deteriorates as the auxiliary dimensions grow or as supported magnitudes approach zero.

The finite nature of the comparison enters in several ways. The minimum argument used a single projective space for the product, the homomorphism argument used finite sorts, and the phase estimates used positive contraction values in the actual auxiliary dimensions. Even the power conclusion of Corollary~\ref{powerscor} compares exact powers at a specified integer. None of these arguments permits a conversion of a growing sequence of tensors at an improved asymptotic rate to be replaced by a single-copy conversion.

\phantomsection


\addcontentsline{toc}{section}{References}
\markboth{References}{References}
\begin{thebibliography}{99}
\small
\linespread{1.06}\selectfont\setlength{\itemsep}{.35em}\raggedright
\bibitem{Bennett}
C.~H.~Bennett, S.~Popescu, D.~Rohrlich, J.~A.~Smolin and A.~V.~Thapliyal.
Exact and asymptotic measures of multipartite pure state entanglement.
\arx{quant-ph/9908073}.

\bibitem{Borel}
A.~Borel.
\emph{Linear Algebraic Groups}, 2nd ed.
Graduate Texts in Mathematics 126, Springer, 1991.
\doiurl{10.1007/978-1-4612-0941-6}.

\bibitem{BMW}
P.~A.~Brooksbank, J.~Maglione and J.~B.~Wilson.
Exact sequences of inner automorphisms of tensors.
\arx{1812.00275}.

\bibitem{Scaling}
P.~B\"urgisser, C.~Franks, A.~Garg, R.~Oliveira, M.~Walter and A.~Wigderson.
Efficient algorithms for tensor scaling, quantum marginals and moment polytopes.
\arx{1804.04739}.

\bibitem{Cai}
J.-Y.~Cai and A.~Govorov.
On a theorem of Lov\'asz that $\hom(\cdot,H)$ determines the isomorphism type of $H$.
\arx{1909.03693}.

\bibitem{ChenRank}
L.~Chen, E.~Chitambar, R.~Duan, Z.~Ji and A.~Winter.
Tensor rank and stochastic entanglement catalysis for multipartite pure states.
\arx{1003.3059}.

\bibitem{CD}
E.~Chitambar and R.~Duan.
Nonlocal entanglement transformations achievable by separable operations.
\arx{0811.3739}.

\bibitem{LOCC}
E.~Chitambar, D.~Leung, L.~Man\v{c}inska, M.~Ozols and A.~Winter.
Everything you always wanted to know about LOCC (but were afraid to ask).
\arx{1210.4583}.

\bibitem{Choi}
M.-D.~Choi.
Completely positive linear maps on complex matrices.
\emph{Linear Algebra Appl.} \textbf{10} (1975), 285--290.
\doiurl{10.1016/0024-3795(75)90075-0}.

\bibitem{Partial}
M.~Christandl, F.~Gesmundo, V.~Lysikov and V.~Steffan.
Partial degeneration of tensors.
\arx{2212.14095}.

\bibitem{Rank}
M.~Christandl, A.~Kj{\ae}rulff Jensen and J.~Zuiddam.
Tensor rank is not multiplicative under the tensor product.
\arx{1705.09379}.

\bibitem{Surgery}
M.~Christandl and J.~Zuiddam.
Tensor surgery and tensor rank.
\arx{1606.04085}.

\bibitem{Datta}
C.~Datta, T.~V.~Kondra, M.~Miller and A.~Streltsov.
Catalysis of entanglement and other quantum resources.
\arx{2207.05694}.

\bibitem{DS}
P.~Diaconis and B.~Sturmfels.
Algebraic algorithms for sampling from conditional distributions.
\emph{Ann. Statist.} \textbf{26} (1998), 363--397.
\doiurl{10.1214/aos/1030563990}.

\bibitem{Duan}
R.~Duan, Y.~Feng, X.~Li and M.~Ying.
Trade-off between multiple-copy transformation and entanglement catalysis.
\arx{quant-ph/0312010}.

\bibitem{DVC}
W.~D\"ur, G.~Vidal and J.~I.~Cirac.
Three qubits can be entangled in two inequivalent ways.
\arx{quant-ph/0005115}.

\bibitem{Network}
D.~Ganz (contributor).
Exact catalytic rigidity of GHZ networks.
\hexp{2701.01811v1}.

\bibitem{Three}
D.~Ganz (contributor).
Local unitary cancellation for three parties and failure for four.
\hexp{2612.12017v1}.

\bibitem{Universal}
D.~Ganz (contributor).
Universal tensor catalysis and exact catalyst spectra.
\hexp{2612.09706v1}.

\bibitem{GRS}
V.~Georgoulas, J.~W.~Robbin and D.~A.~Salamon.
The moment-weight inequality and the Hilbert--Mumford criterion.
\arx{1311.0410v2}.

\bibitem{GPPS}
A.~Ghosh, S.~P.~Pal, A.~Prakash and V.~S.~Shekhawat.
Hypergraph-theoretic characterizations for LOCC incomparable ensembles of multipartite CAT states.
\arx{0709.0063v2}.

\bibitem{Gowers}
W.~T.~Gowers.
Hypergraph regularity and the multidimensional Szemer\'edi theorem.
\emph{Ann. of Math.} (2) \textbf{166} (2007), 897--946.
\arx{0710.3032}.

\bibitem{Hyper}
O.~G\"uhne, M.~Cuquet, F.~E.~S.~Steinhoff, T.~Moroder, M.~Rossi, D.~Bru\ss, B.~Kraus and C.~Macchiavello.
Entanglement and nonclassical properties of hypergraph states.
\arx{1404.6492}.

\bibitem{HLYZ}
H.-L.~Huang, H.~Lu, Y.~Ye and C.~Zhang.
Centers of multilinear forms and applications.
\arx{2110.07915}.

\bibitem{JP}
D.~Jonathan and M.~B.~Plenio.
Entanglement-assisted local manipulation of pure quantum states.
\arx{quant-ph/9905071}.

\bibitem{KN}
G.~Kempf and L.~Ness.
The length of vectors in representation spaces.
In \emph{Algebraic Geometry, Copenhagen 1978},
Lecture Notes in Mathematics 732, Springer, 1979, pp.~233--243.
\doiurl{10.1007/BFb0066647}.

\bibitem{Krause}
H.~Krause.
Krull--Schmidt categories and projective covers.
\arx{1410.2822}.

\bibitem{Lam}
T.~Y.~Lam.
\emph{A First Course in Noncommutative Rings}, 2nd ed.
Graduate Texts in Mathematics 131, Springer, 2001.
\doiurl{10.1007/978-1-4419-8616-0}.

\bibitem{Lovasz}
L.~Lov\'asz.
Operations with structures.
\emph{Acta Math. Acad. Sci. Hungar.} \textbf{18} (1967), 321--328.
\doiurl{10.1007/BF02280291}.

\bibitem{GIT}
D.~Mumford, J.~Fogarty and F.~Kirwan.
\emph{Geometric Invariant Theory}, 3rd ed.
Ergebnisse der Mathematik und ihrer Grenzgebiete (2), vol.~34, Springer, 1994.

\bibitem{Neven}
A.~Neven, D.~Gunn, M.~Hebenstreit and B.~Kraus.
Local transformations of multiple multipartite states.
\arx{2007.06256}.

\bibitem{Nielsen}
M.~A.~Nielsen.
Conditions for a class of entanglement transformations.
\arx{quant-ph/9811053}.

\bibitem{Pineda}
S.~Pineda Montoya (contributor).
Symmetries, conversion rates and exact catalysts.
\hexp{2612.13613v1}, 2026.

\bibitem{Rains}
E.~M.~Rains.
Polynomial invariants of quantum codes.
\arx{quant-ph/9704042}.

\bibitem{Rock}
R.~T.~Rockafellar.
\emph{Convex Analysis}.
Princeton Mathematical Series 28, Princeton University Press, 1970.

\bibitem{Rota}
G.-C.~Rota.
On the foundations of combinatorial theory I. Theory of M\"obius functions.
\emph{Z. Wahrscheinlichkeitstheorie verw. Gebiete}
\textbf{2} (1964), 340--368.

\bibitem{Shafa}
I.~R.~Shafarevich.
\emph{Basic Algebraic Geometry 1. Varieties in Projective Space}, 3rd ed.
Springer, 2013.
\doiurl{10.1007/978-3-642-37956-7}.

\bibitem{Strassen}
V.~Strassen.
The asymptotic spectrum of tensors.
\emph{J. Reine Angew. Math.} \textbf{384} (1988), 102--152.

\bibitem{Turner}
J.~Turner and J.~Morton.
A complete set of invariants for LU-equivalence of density operators.
\arx{1507.03350}.

\bibitem{Embezzle}
W.~van Dam and P.~Hayden.
Embezzling entangled quantum states.
\arx{quant-ph/0201041}.

\bibitem{Vrana}
P.~Vrana.
On the algebra of local unitary invariants of pure and mixed quantum states.
\arx{1101.2514}.

\bibitem{VranaGHZ}
P.~Vrana and M.~Christandl.
Entanglement distillation from Greenberger--Horne--Zeilinger shares.
\arx{1603.03964}.

\bibitem{Walter}
M.~Walter, B.~Doran, D.~Gross and M.~Christandl.
Entanglement polytopes. Multiparticle entanglement from single-particle information.
\arx{1208.0365}.

\end{thebibliography}
\end{document}